\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,xcolor}
\usepackage{enumitem}
\usepackage[colorlinks=true,hyperfootnotes=false,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\setlist{topsep=4pt,itemsep=2pt}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\act}{\operatorname{act}}
\newcommand{\End}{\operatorname{End}}\newcommand{\SL}{\operatorname{SL}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\barw}{\overline\omega}\newcommand{\bara}{\overline\alpha}
\title{Sharp Discriminant Obstructions and Denominator Spectra\\
in Tensor Powers of Quadratic Orders}
\author{Chunqing Liu \and Chuyu Liu}
\date{December 31, 2026}
\begin{document}
\maketitle
\begingroup\renewcommand{\thefootnote}{}\footnotetext{\copyright\ 2026 Chunqing Liu and Chuyu Liu.
This work is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}\endgroup
\begin{abstract}
We study the common denominators that permit exact integral catalysis between
genuine tensor powers attached to an imaginary quadratic order. The auxiliary
tensor is arbitrary, finite, and returned coefficient by coefficient; its three
station dimensions need not agree. We prove a discriminant obstruction that
couples each norm-prime deficit to every discriminant-prime budget, with a
universally sharp coefficient. The proof estimates actual integer columns at
all three stations along one common matching, and removes the auxiliary
error by reusing a fixed catalyst. For the maximal Gaussian order we determine
the complete denominator spectrum at every power, its finite generators,
minimum, recurrence, and stable cost. A recursive construction from coloured
Boolean tilings gives simultaneous integral witnesses in a uniform strict
budget cone for every order under consideration. For norm greater than one,
the stable cost has a positive gap from separate primewise optimization.
For two orders in the same field with the same element and identical separate
primewise spectra, the ratio of the minimum denominators can grow exponentially
with the power, and the stable logarithmic costs can differ by an arbitrarily
large amount. We also give structural reductions of
the unresolved critical boundary for discriminant $-7$, distinguishing an
integral correlated-transfer quotient from the unproved strict filtration
descent that would decide that boundary.
\end{abstract}

\section{Introduction and main results}\label{sec:introduction}
An exact tensor catalyst is a finite tensor that may be used during a
conversion and must be returned with every coefficient unchanged. Over the
integers, this requirement couples the arithmetic at different primes. A
construction that minimizes the cost at one prime may use a different
catalyst from a construction that minimizes it at another. Even when the
separate minima are known at every prime, their simultaneous cost can remain
undetermined.

We study this distinction for multiplication tensors of quadratic orders.
The rational splitting of such a tensor is elementary. Its integral tensor
powers, however, retain congruences between the split components. Our main
results quantify the cost of those congruences, determine it exactly for
$\Z[i]$, and show that changing the order within a fixed quadratic field can
change the stable cost by an arbitrarily large amount.

\subsection{The tensor model}
Fix
\begin{equation}\label{eq:data}
\begin{gathered}
R=\Z[\omega],\qquad \omega^2=h\omega+c,\qquad h^2+4c=-B<0,\\
\alpha=a_0+b_0\omega,\qquad m=N_{E/\Q}(\alpha)>0,
\qquad \gcd(m,|b_0|B)=1,
\end{gathered}
\end{equation}
where $h,c,a_0,b_0$ are integers and $E=\Q(\omega)$.
Let $A_R$ be the multiplication tensor of $R$ in the basis $(1,\omega)$,
and let $C_\alpha$ be multiplication followed by multiplication of the output
by $\alpha$. Put
\[
X=A_R\oplus mA_R,\qquad Y=C_\alpha\oplus C_\alpha.
\]
Direct sums are simultaneous at the three stations. Tensor products group
indices station by station; $\boxtimes$ emphasizes an auxiliary factor.
For a bilinear map $T$ our coefficient convention is
\[
\act(F_1,F_2,F_3)T(x,y)=F_3T(F_1^{\mathsf T}x,F_2^{\mathsf T}y).
\]
For $n\ge1$, let $S_n$ be the set of positive integers $D$ for which there
are a nonzero integer three-tensor $K$ of some finite format
$(d_1,d_2,d_3)$ and integer matrices $F_i$ such that
\begin{equation}\label{eq:model}
\act(F_1,F_2,F_3)(X^{\otimes n}\boxtimes K)
   =D^3(Y^{\otimes n}\boxtimes K).
\end{equation}
There is no bound on the $d_i$, and no equality between them is required.
The same tensor $K$ occurs on both sides. No algebra structure is prescribed
on $K$, and its centroid is not assumed semisimple. Each original system station has
rank $4^n$: throughout the paper $X^{\otimes n}$ is the actual tensor power.

Write
\[
M_n=\min S_n,\quad e_r=v_r(m),\quad a_r=v_r(D),\quad
b_\ell=v_\ell(B),\quad k_\ell=v_\ell(D).
\]
The norm primes $r\mid m$ and discriminant primes $\ell\mid B$ are disjoint.
Unless stated otherwise $m>1$. If $m=1$, multiplication by
$\alpha^{\otimes n}$ on the output gives $S_n=\Z_{>0}$.
An arrow $U\longrightarrow V$ below denotes an identity given by three
integer station matrices without an auxiliary tensor; any catalytic use of
an arrow will be stated explicitly.

\subsection{Four main results}
\begin{mainthm}[Universal discriminant obstruction]\label{main:obstruction}
For every datum \eqref{eq:data}, every $n\ge1$, and every actual witness
\eqref{eq:model},
\begin{equation}\label{eq:main-obstruction}
ne_r\le6a_r,\qquad
b_\ell(ne_r-3a_r)\le2e_rk_\ell
\quad(r\mid m,\ \ell\mid B).
\end{equation}
The coefficient $2$ is sharp uniformly over these data, including the
prime $2$ among the discriminant primes.
\end{mainthm}
The proof in Section~\ref{sec:universal-obstruction} uses a fixed catalyst
repeatedly. Its finitely many primitive components give a uniform error
independent of the number of repetitions. The two norm embeddings confine
the target roots of a heavy source to a weight interval. Finite differences
then force divisibility of original integer columns at the discriminant
prime. A dual-frame identity cancels the apparent input denominators, so
three positive valuation bounds enter the same matched tensor equation.

\begin{mainthm}[Complete Gaussian spectrum]\label{main:gaussian}
For $R=\Z[i]$ and every $n\ge1$,
\begin{equation}\label{eq:main-gaussian}
D\in S_n\quad\Longleftrightarrow\quad
ne_r\le6a_r\ \hbox{and}\ ne_r\le3a_r+e_rv_2(D)
\quad(r\mid m).
\end{equation}
In particular, with
\[
A_r(n,k)=\max\!\left\{\ceil{ne_r/6},\ceil{e_r(n-k)/3}\right\},
\qquad G_{n,k}=2^k\prod_{r\mid m}r^{A_r(n,k)},
\]
one has
\[
S_n=\bigcup_{k=0}^{\ceil{n/2}}G_{n,k}\Z_{>0},\qquad
M_n=\min_{0\le k\le\ceil{n/2}}G_{n,k}.
\]
The stable cost is
\[
L(R,\alpha):=\lim_{n\to\infty}\frac{\log M_n}{n}
=\min\!\left\{\frac{\log m}{3},
                 \frac{\log m}{6}+\frac{\log2}{2}\right\}.
\]
\end{mainthm}
Section~\ref{sec:gaussian} reduces the minimum to at most four candidates
when $m>8$, proves the exact recurrence $M_{n+6}=8mM_n$ for $n\ge4$,
and treats the remaining nontrivial Gaussian norm $m=5$ separately.
It also determines the auxiliary budget on the norm-optimal face; for
example, $m^j2^k\in S_{6j}$ holds exactly when $k\ge3j$.
The sufficiency comes from a two-copy identity on the original Gaussian
lattice, rather than from a separate realization at each prime.

\begin{mainthm}[Recursive simultaneous realization]\label{main:recursive}
Let $N_j=2\cdot8^j$. For every $j\ge0$ there are integer station matrices
giving
\begin{equation}\label{eq:main-recursive}
X^{\otimes N_j}\longrightarrow
m^{N_j/2}B^{(6N_j+2)/7}Y^{\otimes N_j}.
\end{equation}
For arbitrary $n,D$, put
\[
\lambda=\max\!\left(0,\max_{r\mid m}
                         \left(n-\frac{3a_r}{e_r}\right)\right).
\]
If $ne_r\le6a_r$ for every $r\mid m$, and either $\lambda=0$ or
\begin{equation}\label{eq:main-strictcone}
7k_\ell>4b_\ell\lambda\qquad(\ell\mid B),
\end{equation}
then $D\in S_n$. One finite integer catalyst realizes all the inequalities
simultaneously.
\end{mainthm}
The construction in Section~\ref{sec:construction} first realizes a
coloured Boolean tiling by original-order integer matrices. A capacity
condition gives one complete matching of all components. A two-variable
stochastic-dominance identity proves that this condition survives every
stage of a recursion. The strict inequality in
\eqref{eq:main-strictcone} allows a finite recursion level to be selected;
no conclusion at its limiting equality boundary is implicit.

\begin{mainthm}[Stable cost and separation of orders]\label{main:cost}
For every datum \eqref{eq:data} with $m>1$, the stable cost exists and
\[
L(R,\alpha)-\frac{\log m}{6}
\ge\min\!\left\{\frac{\log m}{6},\frac{\log B}{4}\right\}>0.
\]
If $B^3\ge m^2$, then $L(R,\alpha)=\log(m)/3$.
For any odd prime $q$, put $t=q^2+4$ and $\alpha=(2+qi)^6$.
The orders $R_1=\Z[i]$ and $R_q=\Z[qi]$ with this same element satisfy
\eqref{eq:data} and have identical separate primewise denominator spectra.
Nevertheless, for every $n\ge1$,
\[
\frac{M_n(R_q)}{M_n(R_1)}\ge q^{\ceil{n/2}},\qquad
L(R_q,\alpha)-L(R_1,\alpha)\ge\frac12\log q.
\]
\end{mainthm}
Here a separate primewise spectrum is the projection
$\{v_p(D):D\in S_n\}$ at a single prime $p$. The theorem does not assert
equality of joint valuation constraints. This distinction is essential:
the witnesses attaining the separate minima need not be the same.
Section~\ref{sec:cost} proves the assertions and gives the general upper
and lower stable bounds.

\subsection{The critical boundary and earlier work}
For $\omega^2=\omega-2$ and $\alpha=\omega$, the ordinary minimum is
$M_n=2^{\ceil{n/3}}$. If
\[
h_j=\min\{k\ge0:2^j7^k\in S_{6j}\},\qquad h_0=0,
\]
then
\[
\ceil{3j/2}\le h_j\le\floor{12j/7}+1,\qquad
\frac32\le\lim_{j\to\infty}\frac{h_j}{j}\le\frac{12}{7}.
\]
Conjecture~\ref{conj:seven-atom} asks whether $1372=2^2 7^3$ belongs to
$S_{12}$. Its affirmative answer would give the complete joint spectrum
for this datum. It is not proved here. We give an equivalent four-copy
formulation, an obstruction for every catalyst whose centroid on its effective
supports has one primitive idempotent after extension to $E$, and an integral
quotient preserving the complete correlated transfer
and a unit eigenvalue. The last quotient does not establish strict
filtration descent.

The ordered-monoid viewpoint on resource conversion and catalytic rates is
developed by Fritz~\cite{fritz}. The asymptotic spectrum of tensors over
fields, including universal spectral points, is treated by
Christandl, Vrana, and Zuiddam~\cite{cvz}. These provide context for the
conversion order; the arithmetic cost here also records integral lattice
constraints. The mixed-power catalyst used below is classical in exact
form, with earlier constructions in entanglement catalysis
\cite{duan}; we include its elementary proof.

For arithmetic tensor catalysis, \cite{p0} treats one-copy Galois matching,
widths, and determinantal costs under its stated hypotheses.
The general saturation and positive-diagonal spectrum constructions of
\cite{p1} do not determine the spectra of the integral powers studied here.
The common-series descent criterion in \cite{p2} distinguishes separate
local witnesses from a common global witness. Proposition~3.3 of \cite{p2}
already gives $S_1=5\Z_{>0}$ for the Gaussian example $\alpha=2+i$.
The finite-format theory of \cite{p3} treats specified station dimensions
and image lattices. The order and ideal-class
classification in \cite{p7} concerns catalysts attaining prescribed
determinantal bounds. The discriminant criterion of \cite{p12} concerns
conversion between quadratic multiplication tensors in a different family.
General exact catalyst spectra can encode substantially broader arithmetic
conditions~\cite{ganz}.

We use centroid decomposition in the spirit of the theory of centers of
multilinear forms~\cite{huang}, and prove the version for independent
station spaces needed here. The four-way trade underlying the Boolean
construction is a classical object~\cite{trade}; we prove its specific
colour rule, tiling, and recursive capacity properties. Neither these
classical ingredients nor the one-copy specializations are claimed as new.
All arguments needed for the stated results are included below.

\section{A common matching and the discriminant bound}
\label{sec:universal-obstruction}

There are two useful ways to read the same integer conversion. At a
prime dividing the norm, the two evaluations of the order separate
integrally. They confine the image of the source summand of largest
weight to a band of root words. At a prime dividing the discriminant,
the evaluations are close. Vanishing below the band then forces
divisibility of actual columns at \emph{each} of the three stations.
The point of the matching argument is to use all three estimates in
one tensor identity.

Keeping the multiplier explicit will allow us to apply the column
estimates to a four-copy conversion later.

\begin{theorem}[Obstruction for an integral multiplier]\label{thm:universal-obstruction}
Suppose that \eqref{eq:model} holds with a positive integer \(\rho\)
in place of \(D^3\). For every \(r\mid m\) and \(\ell\mid B\),
\begin{equation}\label{eq:raw-obstruction}
 ne_r\leq 2v_r(\rho),\qquad
 3b_\ell\bigl(ne_r-v_r(\rho)\bigr)\leq 2e_r v_\ell(\rho).
\end{equation}
In particular, \(\rho=D^3\) gives \eqref{eq:main-obstruction}.
\end{theorem}

Throughout the proof we fix one witness, including its catalyst.

\subsection{Supports and reuse}

Over a field, the support of a tensor at station \(i\) is the column
space of the flattening with that station as row index. A tensor is
\emph{concise} if all three supports are full.

\begin{lemma}[Reduction to the supports]\label{lem:support}
We may take \(K\) concise over \(\Q\) and the station matrices square
and invertible over \(\Q\). Reduction to this form uses integral maps
and preserves the exact return of the catalyst.
\end{lemma}

\begin{proof}
Fixing either input of multiplication at the unit gives the identity
from the other input to the output. These two slices give full rank
at all three stations of \(A_R\). Multiplication by \(\alpha\) is
invertible over \(\Q\), so
\(X\) and \(Y\) are concise as well. Flattenings of grouped products
are Kronecker products up to row and column permutations. If \(W_i\)
is the rational support of \(K\) in its \(i\)th ambient space
\(\Q^{d_i}\), both system--catalyst supports are therefore
\(\Q^{4^n}\otimes W_i\).

The sublattice \(W_i\cap\Z^{d_i}\) is saturated, hence a direct summand
of \(\Z^{d_i}\). Choose a basis inclusion \(E_i\) and an integral
retraction \(R_i\) with \(R_iE_i=I\). The tensor
\(K'=\act(R_1,R_2,R_3)K\) is integral and concise, and applying the
\(E_i\) recovers \(K\) since each \(E_iR_i\) fixes \(W_i\) pointwise.
Insert the inclusions on the source and the retractions on the target.
The new integer matrices \((I\otimes R_i)F_i(I\otimes E_i)\) give
the required identity with \(K'\) on both sides. They are square,
and the image of each contains the full target support by the
flattening identity. Thus each has full rank. This argument is separate
at each station and imposes no equality on the three catalyst dimensions.
\end{proof}

Write \(K\) again for the reduced tensor and \(d_i\) for its
three dimensions.

\begin{lemma}[Sequential reuse]\label{lem:reuse}
For each \(t\geq1\), putting \(N=nt\), there are integral station
matrices \(G_i\), invertible over \(\Q\), such that
\begin{equation}\label{eq:reused}
 \act(G_1,G_2,G_3)(X^{\otimes N}\boxtimes K)
   =\rho^t(Y^{\otimes N}\boxtimes K).
\end{equation}
The array \(K\) is independent of \(t\).
\end{lemma}

\begin{proof}
Apply the given maps to one batch of \(n\) copies and \(K\), acting
by the identity on the other batches. The exact return of \(K\) allows
the next batch to use the same maps and the same array. After \(t\)
steps the scalar is \(\rho^t\). All changes in the order of factors
are product-basis permutations, so the composites are integral and
invertible over \(\Q\).
\end{proof}

\subsection{Primitive summands and their matching}

We recall the common center argument of
\cite[Lemmas~2.2 and 2.3]{p0}. For the related theory of multilinear
forms see \cite[Theorem~1.2]{huang}. We include the details for three
independent station spaces, keeping track of the ambient matrices.

For a concise tensor \(T\) over a field, its \emph{centroid} consists
of triples \(P=(P_i)_{i=1}^3\) of endomorphisms whose actions on
\(T\) at their respective stations are equal. Write \(P_i^{[i]}\)
for action at station \(i\) alone. An idempotent of the centroid
selects the tensor \(P_i^{[i]}T\), independently of \(i\). It is
primitive if it is nonzero and has no decomposition into two nonzero
orthogonal idempotents.

\begin{lemma}[Primitive summands]\label{lem:center}
The centroid is a finite-dimensional commutative algebra. Its primitive
idempotents form a finite complete orthogonal system. Their selected
tensors are concise on the respective images of the three idempotent
matrices. An invertible three-station map carries these summands by a
common bijection. For a direct sum of nonzero scalar multiples of
\(T\), the primitive idempotents are indexed by a summand label and
a primitive idempotent of the centroid of \(T\).
\end{lemma}

\begin{proof}
Conciseness makes \(A\mapsto A^{[i]}T\) injective at every station.
For two common actions \(P,Q\) and distinct \(i,j,k\), suppress the
superscripts indicating stations. Then
\[
 P_iQ_iT=P_iQ_jT=Q_jP_iT=Q_jP_kT
       =P_kQ_jT=P_kQ_iT=Q_iP_kT=Q_iP_iT .
\]
Thus \(P_iQ_i=Q_iP_i\), and \(P_iQ_iT=Q_jP_jT=P_jQ_jT\) gives
closure under multiplication.

Split the identity into orthogonal idempotents until each is primitive.
The ranks in any one station add under splitting and every nonzero
idempotent has positive rank there, so this process terminates. For
each resulting primitive \(P\) and any idempotent \(Q\), the orthogonal
decomposition \(P=PQ+P(1-Q)\) implies \(PQ=0\) or \(P\). Hence every
idempotent is a sum of a subset of this system, proving completeness
and uniqueness. The selected tensor has \(i\)th support
\(\operatorname{im}P_i\), since its \(i\)th flattening is obtained by
left multiplication by \(P_i\). It lies in the tensor product of
these three images.

Conjugation at the three stations transports the centroid as an
algebra, and a nonzero scalar multiplier leaves it unchanged.
Finally, each coordinate summand projection is in the centroid of a
direct sum. By commutativity every common action is block diagonal.
On each block the scalar cancels from the common-action equations,
so the centroid is the product of the individual centroids.
\end{proof}

Let \(\mathcal J\) be the finite set of primitive tensors of \(K_E\)
over \(E=\Q(\omega)\). For \(J\in\mathcal J\) denote its three
idempotent matrices by \(\pi_{i,J}\), and put
\(V_i(J)=\operatorname{im}\pi_{i,J}\). All these matrices use the
fixed original catalyst coordinates after support reduction. We
require neither semisimplicity of the centroid nor integrality of its
individual idempotents.

\subsection{One splitting over the quadratic field}

Put \(\barw=h-\omega\), \(\delta=\omega-\barw\), and
\[
 \Phi=\begin{pmatrix}1&\omega\\1&\barw\end{pmatrix},
 \qquad \Phi_N=\Phi^{\otimes N}.
\]
Within each outer summand the two input coefficient spaces change
coordinates by \(\Phi_N^{-\mathsf T}\) and the output by \(\Phi_N\).
Indeed, in the corresponding bilinear map the two arguments are
precomposed by \(\Phi_N^{-1}\), so multiplication becomes coordinatewise.
Each station now has system labels \((u,\tau)\) with
\(u,\tau\in\{0,1\}^N\). The outer word \(u\) records the direct-sum
choices. A root bit \(0\) selects \(\omega\), and \(1\) selects
\(\barw\). The system weights on the source and target are respectively
\[
 m^{|u|},\qquad \beta_s=\alpha^{N-|s|}\bara^{|s|}
 \quad\text{at the target label }(v,s).
\]
In particular the target weight is independent of \(v\).

Write \(\widetilde G_i\) for \(G_i\) in these coordinates, leaving the
catalyst coordinates unchanged. By Lemma~\ref{lem:center} there is a
bijection
\[
 ((u,\tau),J)\longmapsto ((v,s),J')
\]
common to all three stations. It is defined over \(E\) before any
valuation is chosen. It also respects conjugation, which complements
every root bit and conjugates the catalyst projections, since
conjugating either one-factor splitting frame interchanges its two rows and
the \(G_i\) are rational.

For a matched pair write \(x=(u,\tau)\), \(y=(v,s)\), and
\(U_i=\widetilde G_i[y,x]\), the \(d_i\)-by-\(d_i\) block in the
ambient catalyst coordinates. Conjugacy of the primitive idempotents
gives
\begin{equation}\label{eq:primitive-row}
 \pi_{i,J'}\widetilde G_i[y,x']
   =\begin{cases}
     U_i\pi_{i,J},&x'=x,\\
     0,&x'\ne x.
   \end{cases}
\end{equation}
In fact the full matrix identity is
\(\widetilde G_i(E_{xx}\otimes\pi_{i,J})
 =(E_{yy}\otimes\pi_{i,J'})\widetilde G_i\), where \(E_{xx}\)
denotes a system coordinate projection. In particular \(U_i\)
restricts to an isomorphism \(V_i(J)\to V_i(J')\).
Define \(H_i=U_i\pi_{i,J}=\pi_{i,J'}U_i\). By applying the source
projection at one station of \eqref{eq:reused} and taking the three
target coordinates \(y\), we obtain
\begin{equation}\label{eq:primitive-match}
 m^{|u|}\act(U_1,U_2,U_3)J
 =m^{|u|}\act(H_1,H_2,H_3)J
 =\rho^t\beta_s J'.
\end{equation}
The two actions agree because each
\(\pi_{i,J}\) fixes \(J\) at its own station. This leaves two ways
of estimating the same component equation.

\subsection{The two places over a norm prime}

For a valuation \(\nu\) write \(c_\nu(T)\) for the minimum of the
valuations of the entries of an array, with \(\nu(0)=+\infty\).
Entrywise expansion gives
\begin{equation}\label{eq:content-action}
 c_\nu\bigl(\act(A_1,A_2,A_3)T\bigr)
 \ \geq\ c_\nu(T)+\sum_{i=1}^3 c_\nu(A_i).
\end{equation}
Fix \(r\mid m\) and abbreviate \(e=v_r(m)\), \(\gamma=v_r(\rho)\).
Call the summand \(u_*=(1,\ldots,1)\) the heavy summand.

\begin{lemma}[Norm bound and weight band]\label{lem:joint}
There are two embeddings \(f,g:E\hookrightarrow\Q_r\) at which
\(\alpha\) has valuations \(e,0\), respectively. We have
\(ne\leq2\gamma\). There is a constant \(C_r\) independent of \(t\)
such that every match from the heavy summand satisfies
\begin{equation}\label{eq:band}
 N-\frac{t\gamma}{e}-C_r\leq |s|
 \leq\frac{t\gamma}{e}+C_r .
\end{equation}
\end{lemma}

\begin{proof}
By coprimality \(r\nmid b_0B\). The residue of \(-a_0/b_0\) is a
root of \(p(X)=X^2-hX-c\) since
\(b_0^2p(-a_0/b_0)=m\). At a root we have
\(p'(X)^2=-B\), so this root and the other root are distinct and
simple, also when \(r=2\). Hensel lifting gives \(f,g\), with \(f\)
corresponding to \(-a_0/b_0\). The second value of \(\alpha\) is a
unit, and the product of the two values is \(m\). Moreover
\((\det\Phi)^2=-B\). The two splitting frames and their inverses
are integral at both places. Thus the \emph{unprojected} blocks
\(U_i\) are integral at both places.

Write \(c_f,c_g\) for content after these embeddings. Applying
\eqref{eq:content-action} to the first action in
\eqref{eq:primitive-match}, with \(u=u_*\) and \(q=|s|\), gives
\begin{align}
 Ne+c_f(J)&\leq t\gamma+e(N-q)+c_f(J'),\label{eq:band-f}\\
 Ne+c_g(J)&\leq t\gamma+eq+c_g(J').\label{eq:band-g}
\end{align}
These are estimates on the original target, with the factors
\(\beta_s\) present. For \(t=1\) choose \(J\) maximizing
\(c_f(J)+c_g(J)\) and any source root word. Adding the two
inequalities gives \(2ne\leq 2\gamma+ne\) by maximality, as desired.

For a real function \(c\) on \(\mathcal J\), set
\(\operatorname{osc}(c)=\max_{\mathcal J}c-\min_{\mathcal J}c\).
For every \(t\), the two inequalities imply \eqref{eq:band} with
\[
 C_r=e^{-1}\max\{\operatorname{osc}(c_f),
                         \operatorname{osc}(c_g)\}.
\]
This is finite since the nonzero \(J\)'s form a fixed finite set.
\end{proof}

Set
\begin{equation}\label{eq:lower-gap}
 L_t=\max\{0,\ceil{N-t\gamma/e-C_r}\}.
\end{equation}
If \(|s|<L_t\), every block
\(\widetilde G_i[(v,s),(u_*,\tau)]\) is zero. Indeed, each target
primitive tensor there has its unique preimage outside the heavy
summand by \eqref{eq:band}. Apply \eqref{eq:primitive-row} for that
preimage and sum over the target primitive idempotents, whose sum is
the identity. Thus the weight gap holds for the images of the entire
heavy station spaces.

\subsection{Integral columns at a discriminant prime}

Fix \(\ell\mid B\), set \(b=v_\ell(B)\) and
\(\kappa=v_\ell(\rho)\), and extend \(v_\ell\) to a valuation
\(\nu\) of \(E\) normalized by \(\nu(\ell)=1\). We have
\(\nu(\delta)=b/2\) because \(\delta^2=-B\).
Both roots are integral. We will use only integral changes of
polynomial coefficients at this place. Put \([N]=\{1,\ldots,N\}\).

\begin{lemma}[Divisibility from a weight gap]\label{lem:column-gap}
Suppose a matrix-valued function on \(\{0,1\}^N\) is given by
\[
 F(x)=\sum_{T\subseteq[N]} Z_T\prod_{j\in T}(\omega-\delta x_j)
\]
with all \(Z_T\) integral at \(\nu\). If \(F\) vanishes for
\(|x|<L\), where \(0\leq L\leq N\) is an integer, then
\begin{equation}\label{eq:coldiv}
 c_\nu(F(x))\geq Lb/2\qquad (x\in\{0,1\}^N).
\end{equation}
\end{lemma}

\begin{proof}
In the multilinear expansion \(F(x)=\sum_A C_A\prod_{j\in A}x_j\)
we have
\[
 C_A=(-\delta)^{|A|}\sum_{T\supseteq A}\omega^{|T|-|A|}Z_T
     =\sum_{T\subseteq A}(-1)^{|A|-|T|}F(\mathbf 1_T).
\]
The first expression gives divisibility by \(\delta^{|A|}\) and the
second gives exact vanishing when \(|A|<L\). All surviving terms have
valuation at least \(Lb/2\). The two identities involve only addition
and multiplication and apply unchanged at \(\ell=2\).
\end{proof}

For the inputs, one must account for the dual evaluation frame.
The integral matrix \(J_0\) in
\begin{equation}\label{eq:dual}
 \Delta\Phi^{-\mathsf T}=\Phi J_0,\qquad
 \Delta=\operatorname{diag}(\delta,-\delta),\qquad
 J_0=\begin{pmatrix}-h&1\\1&0\end{pmatrix}
\end{equation}
has determinant \(-1\). The identity follows by multiplication.
For a root word \(s\) put \(d_s=(-1)^{|s|}\delta^N\). Tensoring
\eqref{eq:dual} yields
\begin{equation}\label{eq:dualN}
 \operatorname{diag}(d_s)\Phi_N^{-\mathsf T}
     =\Phi_NJ_0^{\otimes N},\qquad
 \frac{d_s}{d_\tau}=(-1)^{|s|-|\tau|}.
\end{equation}
In particular, with \(e_1,e_\omega\) the two standard coordinate
vectors in the original basis, we have
\[
 \Phi_N^{-\mathsf T}e_\omega^{\otimes N}=(d_\tau^{-1})_\tau,
 \qquad \Phi_Ne_1^{\otimes N}=(1)_\tau.
\]

In the heavy summand take the original system column
\(e_\omega^{\otimes N}\) at either input and \(e_1^{\otimes N}\) at
the output. Tensor it in turn with each of the \(d_i\) standard
catalyst vectors at that station. Apply \(G_i\), split the target,
and multiply the input rows at \((v,s)\) by \(d_s\). Let
\(B_{i,v}(s)\) be the matrix of the resulting catalyst columns.
Equivalently,
\begin{equation}\label{eq:adjusted-column}
 B_{i,v}(s)=\sum_{\tau\in\{0,1\}^N}\epsilon_i(s,\tau)
             \widetilde G_i[(v,s),(u_*,\tau)],
 \qquad
 \epsilon_i(s,\tau)=
 \begin{cases}
 d_s/d_\tau,&i=1,2,\\
 1,&i=3.
 \end{cases}
\end{equation}
Equation \eqref{eq:dualN} shows that, in forming each \(B_{i,v}\),
one evaluates an integer matrix of columns in the original product
basis. At the inputs the extra change of basis is \(J_0^{\otimes N}\).
At the output no adjustment is needed. Thus the function has exactly
the form in Lemma~\ref{lem:column-gap}, with integer \(Z_T\).
It vanishes for \(|s|<L_t\), so
\[
 c_\nu(B_{i,v}(s))\ \geq\ L_t b/2 .
\]

\begin{lemma}[Three simultaneous column bounds]\label{lem:three-columns}
There is a constant \(C_\nu\), independent of \(t\) and of the chosen
match, such that at every heavy match the three projected matrices in
\eqref{eq:primitive-match} satisfy
\begin{equation}\label{eq:Hdiv}
 c_\nu(H_i)\geq L_t b/2-C_\nu\qquad(i=1,2,3).
\end{equation}
\end{lemma}

\begin{proof}
For the match \(((u_*,\tau),J)\mapsto((v,s),J')\) apply
\(\pi_{i,J'}\) to \eqref{eq:adjusted-column}. By
\eqref{eq:primitive-row} every other source root contributes zero,
and we obtain the matrix identity
\begin{equation}\label{eq:matched-column}
 \pi_{i,J'}B_{i,v}(s)=\epsilon_i(s,\tau)H_i .
\end{equation}
The ratios in \eqref{eq:dualN} are signs, so the two powers of
\(\delta\) from the dual frames cancel at each input. Projection
costs at most
\[
 C_\nu=\max\bigl(\{0\}\cup
  \{-c_\nu(\pi_{i,J}) : 1\leq i\leq3,\ J\in\mathcal J\}\bigr),
\]
a fixed number. This proves \eqref{eq:Hdiv} on the full catalyst
coordinate spaces, with the same source and target at all three
stations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal-obstruction}]
The elements \(m,\alpha,\bara\) are units at \(\nu\), since
\(\ell\nmid m\) and \(\alpha,\bara\) are integral with product \(m\).
Use the action of the \(H_i\) in \eqref{eq:primitive-match} for any
heavy match. By \eqref{eq:content-action} and \eqref{eq:Hdiv},
\[
 t\kappa+c_\nu(J')\geq c_\nu(J)+\frac{3b}{2}L_t-3C_\nu .
\]
The last possible loss from the tensor contents is bounded by
\(\operatorname{osc}(c_\nu)\) on \(\mathcal J\). In particular every
constant here is fixed before \(t\) tends to infinity. Dividing by \(t\)
and using \eqref{eq:lower-gap} gives
\[
 \kappa\geq\frac{3b}{2}\max\{0,n-\gamma/e\}.
\]
Together with Lemma~\ref{lem:joint} this yields
\[
 ne\leq 2\gamma,\qquad 3b(ne-\gamma)\leq 2e\kappa .
\]
Taking \(\rho=D^3\) gives \(ne_r\leq6a_r\) and
\(b_\ell(ne_r-3a_r)\leq2e_rk_\ell\).
All prime pairs were tested on the same witness. This proves the
inequalities in Theorem~\ref{main:obstruction}. Universal sharpness
will follow from the integral Gaussian identity \eqref{eq:gaussraw}
in Section~\ref{sec:construction}.
\end{proof}

\section{Integral constructions on tensor powers}\label{sec:construction}

One can always convert one copy of \(X\) to \(mY\). To economize on
the primes dividing \(m\), we shall convert a block of \(N\) copies at
a cost of only \(m^{N/2}\) at these primes. The price is a second
factor supported on the primes dividing \(B\). We first explain how
one such identity controls a range of simultaneous budgets. We then
give two constructions of the identity. The first uses the precise
image of a relative evaluation map. The second uses many translates
of a set of roots and keeps track of their capacities under iteration.

\subsection{From a block identity to one catalyst}

Write \(U\longrightarrow V\) for an identity given by three integer
station matrices, with no auxiliary tensor. Thus a scalar written on
the right of such an arrow is the actual scalar multiplying the tensor.
It need not be a cube.

\begin{lemma}[Extraction of a power]\label{lem:extract}
Suppose that \(U,V,K_0\) are nonzero integer tensors and \(t\ge 1\).
If
\[
 U^{\otimes t}\boxtimes K_0\longrightarrow
 V^{\otimes t}\boxtimes K_0,
\]
then \(U\boxtimes K\longrightarrow V\boxtimes K\), where the finite
nonzero integer tensor \(K\) can be taken to be
\begin{equation}\label{eq:extraction-catalyst}
 K=\left(\bigoplus_{j=0}^{t-1}
 U^{\otimes(t-1-j)}\boxtimes V^{\otimes j}\right)\boxtimes K_0 .
\end{equation}
Here a zeroth power denotes the scalar unit.
\end{lemma}
\begin{proof}
This is the mixed-power construction used in \cite{p1}.
For its majorization counterpart see \cite{duan}.
In \(U\boxtimes K\), use the given maps on summand \(0\). This
produces the final summand of \(V\boxtimes K\), indexed by \(t-1\).
For \(1\le j<t\), summand \(j\)
of the source and summand \(j-1\) of the target both have \(t-j\)
factors \(U\) and \(j\) factors \(V\) along with \(K_0\).
Use factor permutations and the identity on \(K_0\).
The same permutation of summands at the three stations uses each
target summand once. All these maps are integral, including when
\(V\) already contains a scalar. That scalar remains in every copy
of \(V\) in \eqref{eq:extraction-catalyst} on both sides.
\end{proof}

Let \(M_z\) denote multiplication by \(z\) in the order in use.
Taking identity inputs and the two output blocks \(mM_\alpha\)
and \(M_\alpha\) gives
\begin{equation}\label{eq:pure-map}
 X\longrightarrow mY.
\end{equation}
For \(m>1\) put
\[
 \lambda=\max\left\{0,\ \max_{r\mid m}
                         \left(n-\frac{3a_r}{e_r}\right)\right\}.
\]
The norm bounds \(ne_r\le 6a_r\) give \(0\le\lambda\le n/2\).

\begin{lemma}[Simultaneous use of a block]\label{lem:mix-block}
Let \(N>0\) be even. Suppose \(H\) is a positive integer supported
on the primes dividing \(B\) and there is an identity
\begin{equation}\label{eq:mix-input}
 X^{\otimes N}\longrightarrow m^{N/2}H\,Y^{\otimes N}.
\end{equation}
If \(m>1\) and
\[
 ne_r\le 6a_r\quad(r\mid m),\qquad
 2\lambda v_\ell(H)\le 3N k_\ell\quad(\ell\mid B),
\]
then \(D\in S_n\).
\end{lemma}
\begin{proof}
Choose an integer \(t\ge1\) such that \(p=2t\lambda/N\) is integral.
Take \(p\) copies of \eqref{eq:mix-input} and \(nt-Np=t(n-2\lambda)\)
copies of \eqref{eq:pure-map}. This gives one identity at power
\(nt\), with scalar
\[
 \sigma=m^{nt-Np/2}H^p=m^{t(n-\lambda)}H^p .
\]
At \(r\mid m\) its valuation is \(te_r(n-\lambda)\le3ta_r\).
At \(\ell\mid B\) the valuation is \(p v_\ell(H)\le 3tk_\ell\).
The two sets of primes are disjoint and together contain every
prime divisor of \(\sigma\). Thus \(D^{3t}/\sigma\) is an integer.
Multiply the output map by this integer. Regrouping the original
factors gives the hypothesis of Lemma~\ref{lem:extract} with
\(U=X^{\otimes n}\), \(V=D^3Y^{\otimes n}\) and \(K_0=1\).
In particular, all the primes use the same \(t\), the same product
of maps and the same returned tensor. When \(\lambda=0\) one may
take \(t=1\) and \(p=0\).
\end{proof}

\subsection{The relative evaluation lattice and two copies}

Put \(g=\gcd(2,h)\), \(q=B/g\) and \(C=Bq=B^2/g\).
The factor \(g\) matters at the prime \(2\).

\begin{lemma}\label{lem:lattice}
The algebra homomorphism
\[
 \Psi\colon R\otimes_{\Z}R\longrightarrow R^2,\qquad
 x\otimes y\longmapsto (xy,x\overline y)
\]
is injective. Its image and the rational integers in \(\delta R\)
are given by
\[
 \Lambda=\{(z_0,z_1)\in R^2:z_0-z_1\in\delta R\},
 \qquad \delta R\cap\Z=q\Z .
\]
\end{lemma}
\begin{proof}
Using the first factor as coefficient ring, the columns are
\((1,1)\) and \((\omega,\overline\omega)\). The determinant is
\(-\delta\ne0\) and the inverse sends a pair to the coefficients
\(z_0-\omega b,b\) with \(b=(z_0-z_1)/\delta\).
For \(a,b\in\Z\) we have
\[
 \delta(a+b\omega)=(2a+bh)\omega+2bc-ah .
\]
This is rational precisely when \(2a+bh=0\), in which case the
value is \(-bB/2\). The possible \(b\)'s are all multiples of
\(2/g\), which proves the assertion.
\end{proof}

\begin{proposition}[Two-copy identity]\label{prop:pair}
There are three integer matrices of size \(16\) giving
\begin{equation}\label{eq:rawpair}
 X^{\otimes2}\longrightarrow CmY^{\otimes2}.
\end{equation}
\end{proposition}
\begin{proof}
Group the outer bits \(u=(u_1,u_2)\) and apply \(\Psi\) in each of
the four blocks. The new coordinates are indexed by
\(a=(u_1,u_2,e)\), with \(e=0,1\) indicating the relative component.
The lattice here is \(\Lambda^{\oplus4}\). On the ambient eight
copies of \(R\) let
\[
 \rho(u_1,u_2,e)=(e,u_2,u_1),\qquad
 (Pz)_{\rho(a)}=z_a,\qquad
 (Wz)_{\rho(a)}=\gamma_u z_a ,
\]
where
\[
 (\gamma_{00},\gamma_{01},\gamma_{10},\gamma_{11})
       =(m\alpha^2,\alpha^2,m,1).
\]
Use \(G=\delta P\) on the two input variables and \(Q=-qW\) on the
output. Since \(q\in\delta R\), every coordinate in either image
lies in \(\delta R\). In particular these maps preserve
\(\Lambda^{\oplus4}\), even though the coordinate permutation alone
need not preserve it. Pull them back to the original product basis,
retaining the letters \(G,Q\) for the resulting integer matrices.

In relative coordinates the target multipliers are
\(\beta_0=\alpha^2\) and \(\beta_1=\alpha\overline\alpha=m\).
Since \(\rho\) is an involution, the source coordinate \(a\)
receives both variables from \(\rho(a)\), each multiplied by
\(\delta\). Returning the product to \(\rho(a)\) gives the multiplier
\[
 (-q)\delta^2m^{u_1+u_2}\gamma_u=Cm\beta_{u_1},
\]
where \(u_1\) is precisely the relative bit of \(\rho(a)\).
Thus the required three matrices in the original basis are
\(G^{\mathsf T},G^{\mathsf T},Q\).
\end{proof}

\begin{corollary}[The two-copy sufficient bound]\label{thm:inner}
Write \(d_\ell=v_\ell(C)=2b_\ell-v_\ell(g)\). Then
\begin{equation}\label{eq:inner}
 \left.
 \begin{aligned}
 ne_r&\le 6a_r &&(r\mid m),\\
 d_\ell(ne_r-3a_r)&\le 3e_r k_\ell &&(r\mid m,\ \ell\mid B)
 \end{aligned}
 \right\}\quad\Longrightarrow\quad D\in S_n .
\end{equation}
\end{corollary}
\begin{proof}
For \(m>1\), maximizing over the norm primes gives
\(d_\ell\lambda\le 3k_\ell\). Apply Lemma~\ref{lem:mix-block}
with \(N=2\), \(H=C\). For \(m=1\) use \eqref{eq:pure-map}.
\end{proof}

\paragraph{The Gaussian equality case.}
For \(\Z[i]\) in the basis \((1,i)\) we have \(\delta=2i\),
\(\delta R=2R\), \(B=4\) and \(q=2\). Hence the maps above,
with \(G=2iP\) and \(Q=-2W\) in relative coordinates, give
\begin{equation}\label{eq:gaussraw}
 \act(G^{\mathsf T},G^{\mathsf T},Q)(X^{\otimes 2})
       =8mY^{\otimes 2}
\end{equation}
after pullback. Taking \(\alpha=2+i\) gives \(m=5\). The tensor
cube of this identity gives \(40\in S_6\) with the scalar unit as
catalyst. For \(r=5\) and \(\ell=2\) the two sides of the discriminant
bound are
\[
 b_2(6e_5-3a_5)=2(6-3)=6=2e_5k_2 .
\]
This proves the claimed universal sharpness of the coefficient \(2\).

The equality of the ideals \(\delta R=dR\) for some positive rational
integer \(d\), which makes the Gaussian saving especially transparent,
is quite restrictive. Indeed \(\delta/d\) must then be a unit of trace
zero. Its norm is \(1\), so its square is \(-1\). Consequently \(R\)
contains \(i\) and must equal the maximal order \(\Z[i]\).
Conversely any integral basis \((1,\omega)\) of that order has
\(\omega=a\pm i\) for some \(a\in\Z\), and \(\delta R=2R\).
This explains a feature of the construction alone. It gives no lower
bound for other possible constructions.

\subsection{From a coloured Boolean tiling to integer matrices}
\label{sec:tiling}

Write \(\mathcal R_N=R^{\otimes_{\Z} N}\) and
\(\beta=\prod_{j=1}^N\alpha_j\), where subscripts indicate tensor
factors. Grouping the basis by the outer word gives
\begin{equation}\label{eq:power-grouping}
 X^{\otimes N}=\bigoplus_{u\in\{0,1\}^N}m^{|u|}A_{\mathcal R_N},
 \qquad
 Y^{\otimes N}=\bigoplus_{v\in\{0,1\}^N}C_\beta .
\end{equation}
Here \(C_\beta\) means multiplication in \(\mathcal R_N\) followed
by multiplication by \(\beta\). Over \(E\) each outer block has a cube
of \(2^N\) roots. Bit \(0\) selects \(\omega\) and bit
\(1\) selects \(\overline\omega\). We write \(s\oplus w\) for bitwise
addition modulo \(2\), \(\overline s\) for the complement, and
\(|s|\) for the weight. Degree on the cube means the total degree
of the unique multilinear polynomial with the prescribed values.

A tile \(T\) will supply a set of roots on which to move the three
stations together. If a translate of \(T\) avoids both ends of the
weight range, multiplication by \(\beta\) on that translate absorbs
some of the large source power \(m^{|u|}\). The following criterion
quantifies this observation.

\begin{theorem}[Coloured tilings]\label{thm:compiler}
Let \(N>0\) be even and suppose that the translates \(T\oplus w\),
\(w\in W\), partition \(\{0,1\}^N\). Let \(h_1,h_2,h_3\) be
integer-valued functions on this cube, each supported exactly on \(T\).
Suppose, for nonnegative integers \(d_i\), that
\begin{equation}\label{eq:colour-data}
 \deg h_i\le d_i,\qquad
 h_i(\overline s)=(-1)^{d_i}h_i(s),\qquad
 \prod_{i=1}^3h_i(s)=\mathbf 1_T(s).
\end{equation}
Set
\[
 e(w)=\min_{s\in T\oplus w}|s|,\qquad C_w=N/2+e(w).
\]
If the following Hall inequalities hold,
\begin{equation}\label{eq:hall}
 |W|\sum_{j=t}^N\binom Nj
 \le 2^N\#\{w\in W:C_w\ge t\}
 \qquad (0\le t\le N),
\end{equation}
then there are three integer matrices on the original stations giving
\begin{equation}\label{eq:compiler}
 X^{\otimes N}\longrightarrow
 m^{N/2}B^{(d_1+d_2+d_3)/2}Y^{\otimes N}.
\end{equation}
\end{theorem}

\begin{proof}
On \(T\) the functions take values in \(\{1,-1\}\), since their
integer product there is \(1\). The support and its translates
are invariant under complementation. Multiplying the three parity
relations on the nonempty support shows that
\(d_1+d_2+d_3=2a\) for some integer \(a\).

\smallskip\noindent
\emph{Integral multipliers.}
For a function \(f\) as in \eqref{eq:colour-data}, the coefficient
of \(\prod_{j\in A}x_j\) in its multilinear polynomial is the integer
\[
 \sum_{J\subseteq A}(-1)^{|A|-|J|}f(\mathbf1_J).
\]
In \(E\otimes_{\Z}\mathcal R_N\), put
\begin{equation}\label{eq:colour-multiplier}
 x_j=\frac{\omega-\omega_j}{\delta},\qquad
 z_i=\delta^{d_i}h_i(x_1,\ldots,x_N).
\end{equation}
The unindexed \(\omega\) is in the coefficient field. The coefficients
of \(z_i\) in the squarefree \(\omega_j\)-monomial basis belong to
\(R\) by the degree bound. Conjugation on \(E\) fixes each
\(\omega_j\), sends \(x_j\) to \(1-x_j\), and negates \(\delta\).
The parity relation holds as a polynomial identity, since the two
multilinear polynomials agree at every vertex. Thus every coefficient
of \(z_i\) is fixed by conjugation and belongs to \(R\cap\Q=\Z\).
We have proved \(z_i\in\mathcal R_N\), including at the prime \(2\)
and for nonmaximal orders.

Let \(\tau_w\) conjugate the factors indexed by the ones of \(w\).
It is an integral algebra automorphism. For \(z_i^w=\tau_w(z_i)\)
the split value at \(s\) is \(\delta^{d_i}h_i(s\oplus w)\).
In particular \(z_i^w\) is supported on \(T\oplus w\).

\smallskip\noindent
\emph{The output division.}
We claim the divisibility in the original order
\begin{equation}\label{eq:tilingdiv}
 \beta z_3^w\in m^{e(w)}\mathcal R_N .
\end{equation}
At a prime \(r\mid m\), the polynomial \(x^2-hx-c\) modulo \(r\)
has the simple root \(-a_0/b_0\), since \(r\nmid b_0B\). Its two
roots over \(\Z_r\) differ by a unit. The evaluation matrix and its
inverse are integral and the same holds for their tensor powers.
The two values of \(\alpha\) have valuations \(e_r,0\), in some
order. On \(T\oplus w\) the weight lies between \(e(w)\) and
\(N-e(w)\), so in either orientation the value of \(\beta\) has
valuation at least \(e_re(w)\). Off that translate the
product vanishes. Inverting the integral evaluation matrix proves
divisibility by \(r^{e_re(w)}\) in every original coefficient.
Doing this for all \(r\mid m\) proves \eqref{eq:tilingdiv}, which
is automatic if \(m=1\). Consequently
\[
 |u|\le C_w\quad\Longrightarrow\quad
 m^{N/2-|u|}\beta z_3^w\in\mathcal R_N
\]
even when the displayed exponent of \(m\) is negative.

\smallskip\noindent
\emph{One matching.}
Write \(p=|W|\), \(L_0=2^N/p=|T|\). Sort the outer words \(u(q)\)
by decreasing weight and the masks \(w_*(r)\) by decreasing capacity.
Break ties by numerical order and number the lists starting at zero.
List \(W\) in any order \(w(j)\). Match
\begin{equation}\label{eq:tilingmatch}
 (u(q),w(j))\longmapsto
  \left(v=p(q\bmod L_0)+j,\quad w'=w_*(\lfloor q/L_0\rfloor)\right),
\end{equation}
identifying \(v\) with its \(N\)-bit expansion.
The source list repeats the weight of each outer word \(p\) times,
and the target list repeats the capacity of each mask \(2^N\) times.
In both lists the rank in
\eqref{eq:tilingmatch} is \(pq+j\), since
\(2^N\lfloor q/L_0\rfloor+v=pq+j\). In particular this is a
bijection. If a source weight exceeded its matched capacity, using
that weight as the threshold in \eqref{eq:hall} would give a
contradiction. Hence every match satisfies \(|u|\le C_{w'}\).
Within a match the root \(s\in T\oplus w\) moves to
\(s'=s\oplus w\oplus w'\in T\oplus w'\).

\smallskip\noindent
\emph{The three maps.}
For each match \((u,w)\mapsto(v,w')\) set \(\rho=w\oplus w'\).
Construct the three maps by summing the indicated blocks over all matches.
\begin{align*}
 G_i\colon v\longrightarrow u
    &\qquad M_{z_i^w}\tau_\rho &&(i=1,2),\\
 Q\colon u\longrightarrow v
    &\qquad (-1)^a M_{m^{N/2-|u|}\beta z_3^{w'}}\tau_\rho .
\end{align*}
Every block is integral by the two preceding divisibility arguments.
Use \(F_1=G_1^{\mathsf T}\), \(F_2=G_2^{\mathsf T}\), \(F_3=Q\)
in the original basis. To check the identity, take target variables
\(x,y\). At a fixed source coordinate \((u,s)\) there is just one
\(w\) with \(s\in T\oplus w\). Thus only its match can contribute to
either \(G_1x\) or \(G_2y\) there. Conversely, at the target
coordinate \((v,s')\) only the matched \(w'\) contributes to \(Q\).
All three signs now have argument \(s\oplus w=s'\oplus w'\).
Their product is \(1\). The coefficient of
\(x_{v,s'}y_{v,s'}\) at this coordinate is therefore
\[
 (-1)^a m^{|u|}m^{N/2-|u|}\delta^{2a}\beta_{s'}
      =m^{N/2}B^a\beta_{s'},\qquad
 \beta_{s'}=\alpha^{N-|s'|}\overline\alpha^{|s'|}.
\]
This establishes the equality at every target coordinate with no
mixed products. Evaluation over \(E\) is injective, so the equality
holds for the integer tensors in \eqref{eq:power-grouping}.
\end{proof}

\subsection{A substitution on eight coordinates}\label{sec:recursion}

The construction of the tile rests on two properties of a small
colouring. Its low-order character sums vanish, and its translates
have a controlled range of weights. The first property saves powers
of the discriminant. The second allows a common matching at every
stage. The combinatorial ingredient is a four-way \((8,3,2)\)
Steiner trade of volume eight. For an earlier trade with these
parameters see Golalizadeh and Soltankhah \cite[Example~3]{trade}.
We give the colour rule and the additional translation data explicitly.

Identify \(\mathbb F_2^2\) with the two-bit integers \(0,1,2,3\).
Let \(A\) be the linear map given by \(A(1)=2\), \(A(2)=3\).
Index four ordered pairs by \(g\in\mathbb F_2^2\), with pair
\(g\) occupying positions \(2g,2g+1\), numbered from bit zero.
Let \(S\) be the
set of words with one empty pair \(j\) and one selected position
\(2g+s_g\) in each other pair. Thus \(|S|=4\cdot2^3=32\). Define
\[
 \kappa(x)=A(j)+\sum_{g\ne j}(g+j)s_g \ \in\mathbb F_2^2,\qquad
 f_i(x)=(-1)^{i\cdot\kappa(x)}\quad(x\in S,\ i=1,2,3),
\]
where the dot denotes the binary dot product. Extend the functions
by zero off \(S\). The three nonzero characters have product \(1\),
so \(f_1f_2f_3=\mathbf1_S\).

\begin{lemma}[Local degree and translation data]\label{lem:localtile}
For \(i=1,2,3\),
\[
 \deg f_i\le 5,\qquad
 \deg(f_i(x)+f_i(\overline x))\le 4,\qquad
 \deg(f_i(x)-f_i(\overline x))\le 5 .
\]
The translates of \(S\) by the group
\(V=\{0,42,85,127,128,170,213,255\}\) partition the eight-cube.
The translates of \(S\cup\overline S\) by
\(V_0=\{0,42,85,127\}\) also partition the cube.
\end{lemma}
\begin{proof}
Fix two positions. If they are in one pair, no member of \(S\)
contains both. Otherwise let their pairs be \(a,b\) and the other
pairs \(c,d\). According as the empty pair is \(c\) or \(d\), the four
extensions to \(S\) give two parallel colour lines in direction \(v=c+d\). The difference between the offsets is
\(A(v)+v(s_a+s_b)\). Since \(A\) cycles the three nonzero vectors, this
lies outside the span of \(v\). Hence the four extensions
use each colour once. The sum of each \(f_i\) over triples containing
the fixed two positions is zero. Summing such equations gives the
same assertion for one fixed position and for no fixed positions,
since each relevant triple is counted twice or three times,
respectively.

Identify a word with its set of ones. In \(f_i\) the coefficient
indexed by \(U\) is
\[
 (-1)^{|U|-3}\sum_{\substack{J\subseteq U\\ |J|=3}}f_i(J)
 \qquad (|U|\ge3).
\]
For \(|U|\ge6\), inclusion--exclusion in the at most two missing
positions expresses this sum in terms of the vanishing sums just
proved. Thus \(\deg f_i\le5\). In the variables \(1-2x_j\) total
multilinear degree is unchanged over \(\Q\) and complementation
negates all variables. The sum with the complement contains only
even degrees, proving the other two bounds.

For the tiling, take the map to \(\mathbb F_2^5\) whose components
are the binary dot products with \(15,51,65,68,80\).
On \(S\) the first two parities tell whether the missing pair is in
\(\{0,1\}\) and in \(\{0,2\}\), respectively, and so determine it.
The last three parities compare the first positions of pairs \(0,1,2\)
with the first position of pair \(3\). Since the first position of
the missing pair is zero, all four first positions are recovered.
Together with the missing pair they determine the word. Hence the
restriction to \(S\) is bijective. Each of the eight displayed masks
in \(V\) has zero image, so these masks form the entire kernel.
Thus \(S\) meets each coset once. Finally
\(V=V_0\oplus\langle255\rangle\), and translation by \(255\) is
complementation.
\end{proof}

Suppose now that \(T,W,h_i,d_i\) meet the hypotheses of
Theorem~\ref{thm:compiler} and that every \(b\in T\) has weight
\(N/2\). Write \(S_0=S\), \(S_1=\overline S\), and for a bit \(b\) put
\(f_i^b(x)=f_i(x\oplus(255b))\). On \(N\) blocks of
eight coordinates define
\begin{align}
 h'_i(x_1,\ldots,x_N)
   &=\sum_{b\in\{0,1\}^N}h_i(b)\prod_{j=1}^N f_i^{b_j}(x_j),
      \label{eq:substitute}\\
 T'&=\coprod_{b\in T}\prod_{j=1}^N S_{b_j},\qquad
 W'=\{v\oplus(255w):v\in V_0^N,\ w\in W\},\notag
\end{align}
where \(255w\) denotes the word whose \(j\)th block is \(255w_j\).
Since \(S_0,S_1\) are disjoint, at most one term contributes at any
point. The new functions have common support \(T'\) and product
\(\mathbf1_{T'}\). Every supported word has weight \(3N+2|b|=4N\).
Complementing the physical word complements \(b\), preserving the
old parity sign of each function.

The local tiling uniquely determines \(v\) from any physical word.
After translating by \(v\), the blocks determine a unique word of
bits indicating membership in \(S_0\) or \(S_1\). The old tiling then
determines \(w\). The representation of a mask in \(W'\) is unique
because \(V_0\) is a subgroup and \(255\notin V_0\).
Thus \(T'\) tiles by \(W'\) and
\(|W'|=4^N|W|\).

To bound the degrees, expand \(h_i\) over \(\Q\) in the characters
\((-1)^{\sum_{j\in A}b_j}\), which occur only for \(|A|\le d_i\).
In \eqref{eq:substitute} such a character gives a product with one
factor for each coordinate. On \(A\) the factors are differences
\(f_i^0-f_i^1\), and elsewhere they are sums \(f_i^0+f_i^1\). The degree is at most \(5|A|+4(N-|A|)\).
The substitution itself is integer-valued. Hence the new dimension
and valid degree bounds are
\begin{equation}\label{eq:degreerecurrence}
 N'=8N,\qquad d_i'=4N+d_i.
\end{equation}
In particular the degree bounds retain the required parities.

\subsection{Why the Hall inequalities persist}

\begin{theorem}[Preservation of the matching condition]
\label{thm:hallrecursive}
Under the preceding hypotheses the new tile \(T'\) and masks \(W'\)
satisfy \eqref{eq:hall} in dimension \(8N\).
\end{theorem}
\begin{proof}
For \(v\in V_0\) set
\(\ell_b(v)=\min_{x\in S_b}|x\oplus v|\). We use the following
four possible losses \(c(v)\).
\[
\begin{array}{c|rrrr}
v&0&42&85&127\\ \hline
\ell_0(v)&3&0&1&4\\
\ell_1(v)&5&2&1&2\\
c(v)&0&3&4&3
\end{array}
\qquad \ell_b(v)\ge 3+2b-c(v).
\]
For example, the sizes of the intersection of \(v\) with a word of
\(S\) range from \(0\) to \(0\), \(0\) to \(3\), \(0\) to \(3\),
and \(2\) to \(3\), respectively. This follows by choosing the empty
pair and then the position in each nonempty pair. For \(x\in S\) use
\(|x\oplus v|=3+|v|-2|x\cap v|\), and then complement to obtain the table.

For a fixed new mask the minimal weight equals
\(\min_{b\in T\oplus w}\sum_j\ell_{b_j}(v_j)\), since the blocks
can be minimized separately once \(b\) is fixed. Adding \(4N\)
and using \(C_w=N/2+e(w)\) gives
\begin{equation}\label{eq:capacityrecurrence}
 C'_{v,w}\ge 6N+2C_w-\sum_{j=1}^N c(v_j).
\end{equation}

For a uniform old mask, \eqref{eq:hall} says exactly that \(C_w\)
stochastically dominates \(Z\sim\operatorname{Bin}(N,1/2)\), in the
sense of all upper tails. Choose \(v_1,\ldots,v_N\) independently
and uniformly in \(V_0\), independently of \(w\). The uniqueness of
the mask representation makes the new mask uniform in \(W'\).
Conditioning on \(v\) in \eqref{eq:capacityrecurrence} allows us to
replace \(C_w\) in the lower bound by an independent \(Z\) in the
comparison of upper tails. Realize \(Z\) as a sum of independent
fair bits \(\xi_j\), also independent of \(v\). The new capacity
therefore dominates the sum of \(N\) independent variables
\(Y_j=6-c(v_j)+2\xi_j\), each with probability polynomial
\[
 \mathbb E z^{Y_j}=\frac{P(z)}8,\qquad
 P(z)=z^2+2z^3+z^4+2z^5+z^6+z^8.
\]

One variable falls short. At threshold \(4\) its upper tail is
\(5/8=160/256\), while that of \(\operatorname{Bin}(8,1/2)\) is
\(163/256\). The comparison succeeds for a pair of variables.
For thresholds \(0\le t\le16\) let
\[
 a_t=\sum_{j=t}^{16}
 \left(1024[z^j]P(z)^2-\binom{16}{j}\right).
\]
Multiplying out gives, in increasing order of \(t\),
\[
\begin{aligned}
 (a_0,\ldots,a_8)&=(0,1,17,137,697,1493,1765,3629,6877),\\
 (a_9,\ldots,a_{16})&=(8483,11731,11547,7723,6471,2935,1007,1023).
\end{aligned}
\]
These are the upper-tail differences between \(Y_1+Y_2\) and
\(\operatorname{Bin}(16,1/2)\), multiplied by \(65536\).
All are nonnegative. The other thresholds give equality.
Since \(N\) is even, group the variables into \(N/2\) independent
pairs. Adding an independent variable preserves upper-tail dominance
by conditioning on it. Replacing the pairs one at a time by independent
comparison binomials gives dominance over
\(\operatorname{Bin}(8N,1/2)\). This is exactly the required Hall
condition.
\end{proof}

\subsection{The identities and the strict joint bound}

\begin{theorem}[Integer identities at every level]\label{thm:recursive}
Let \(j\ge0\), \(N_j=2\cdot8^j\) and \(q_j=(6N_j+2)/7\).
There are integer matrices on all three original stations giving
\begin{equation}\label{eq:recursiveidentity}
 X^{\otimes N_j}\longrightarrow m^{N_j/2}B^{q_j}Y^{\otimes N_j}.
\end{equation}
\end{theorem}
\begin{proof}
Begin with the two-coordinate tile and masks
\[
 T_0=\{(0,1),(1,0)\},\qquad W_0=\{(0,0),(1,0)\}
\]
and functions
\[
 h_{1,0}=h_{2,0}=x_2-x_1,\qquad
 h_{3,0}=x_1+x_2-2x_1x_2 .
\]
The two translates partition the square. The functions satisfy
\eqref{eq:colour-data} with bounds \(1,1,2\), and the capacities
\(2,1\) with equal probabilities dominate \(\operatorname{Bin}(2,1/2)\).
The support has constant weight one. Thus \eqref{eq:substitute} and
Theorem~\ref{thm:hallrecursive} apply inductively at every level.
By \eqref{eq:degreerecurrence}, \(d_i-4N/7\) is invariant, giving
\[
 d_{1,j}=d_{2,j}=\frac{4N_j-1}{7},\qquad
 d_{3,j}=\frac{4N_j+6}{7}.
\]
These bounds sum to \(2q_j\). Apply Theorem~\ref{thm:compiler}.
\end{proof}

At the first substitution the support is the disjoint union of
\(S\times\overline S\) and \(\overline S\times S\). Its \(2048\)
points tile the sixteen-cube by \(V\times V_0\).
The degree bounds are \(9,9,10\), yielding \(m^8B^{14}\).
The matrices, of size \(4^{16}\) at this level, are specified by
the colouring, the matching \eqref{eq:tilingmatch} and the integral
multiplication and conjugation maps above.

\begin{theorem}[Joint sufficient budgets]\label{thm:strictcone}
Suppose \(m>1\) and for every \(r\mid m\) we have \(ne_r\le6a_r\).
Then \(D\in S_n\) whenever
\begin{equation}\label{eq:strictcone}
 \lambda=0\quad\text{or}\quad
 7k_\ell>4b_\ell\lambda\quad\text{for every }\ell\mid B .
\end{equation}
At any chosen level \(N=N_j\), the non-strict inequalities
\begin{equation}\label{eq:finitecone}
 k_\ell\ge b_\ell\lambda
              \left(\frac47+\frac{4}{21N}\right)
 \quad(\ell\mid B)
\end{equation}
also suffice.
\end{theorem}
\begin{proof}
For \(H=B^{q_j}\), the condition of Lemma~\ref{lem:mix-block} is
exactly \eqref{eq:finitecone}, since
\(2q_j/(3N)=4/7+4/(21N)\). This proves the finite assertion using
\eqref{eq:recursiveidentity}. For \(\lambda>0\), strictness in
\eqref{eq:strictcone} and finiteness of the set of discriminant
primes allow one level to be chosen for all of them at once.
For \(\lambda=0\), \eqref{eq:pure-map} suffices.
\end{proof}

The correction \(4/(21N)\) is positive at every finite level.
The argument therefore gives no general assertion at equality in
the limiting bound for \(\lambda>0\).

\section{The complete spectrum in the Gaussian order}\label{sec:gaussian}

For the Gaussian order the two inequalities of the obstruction already
describe every power. The reason lies in the integral two-copy map.
In the basis $(1,i)$ the two roots differ by $2i$, so the ideal
$(2i)$ is precisely $2\Z[i]$. The output clearing factor in this map
is therefore $2$. Together with the two input factors, it gives the
scalar $8m$ in \eqref{eq:gaussraw}. One may use this basis without
changing $S_n$. Any other basis $(1,\omega)$ of $\Z[i]$ differs by
a unimodular change of coordinates. The induced maps on the two
dual factors and the output are integral with integral inverses, so
conjugation transports witnesses in both directions at every power
and acts trivially on the catalyst.

\begin{theorem}[Gaussian spectrum]\label{thm:gaussian}
Let $R=\Z[i]$ and $k=v_2(D)$. For $n\ge1$ and $D\ge1$ one has
\begin{equation}\label{eq:gaussian}
 D\in S_n\quad\Longleftrightarrow\quad
 ne_r\le6a_r\ \text{ and }\ ne_r\le3a_r+e_r k
 \quad\text{for every prime }r\mid m.
\end{equation}
In particular, primes outside $2m$ impose no further condition.
Suppose $m>1$. Put
\[
 A_r(n,k)=\max\left\{\ceil{\frac{ne_r}{6}},
                         \ceil{\frac{e_r(n-k)}{3}}\right\},
 \qquad G_{n,k}=2^k\prod_{r\mid m}r^{A_r(n,k)} .
\]
Then
\begin{equation}\label{eq:generators}
 S_n=\bigcup_{0\le k\le\ceil{n/2}}G_{n,k}\Z_{>0},
 \qquad M_n=\min_{0\le k\le\ceil{n/2}}G_{n,k},
\end{equation}
where $k$ ranges over integers.
\end{theorem}

\begin{proof}
The norm $m$ is odd. The discriminant has absolute value $4$, so
Theorem~\ref{thm:universal-obstruction} at $\ell=2$ gives the two
inequalities in \eqref{eq:gaussian}. In the sufficient condition
\eqref{eq:inner} the auxiliary factor is $C=4^2/2=8$, with
$v_2(C)=3$. Thus the sufficient inequalities coincide with the
necessary ones. The construction giving \eqref{eq:inner} takes
a single tensor product of the one-copy and two-copy maps before
extracting a power. It realizes all the norm-prime requirements with
the same returned catalyst. If $m=1$, the inequalities are empty and
the output map with scalar one suffices.

For fixed $k\ge0$, the least allowable exponent at $r$ is $A_r(n,k)$.
Once $k\ge\ceil{n/2}$, this exponent is $\ceil{ne_r/6}$ for every $r$.
Consequently each feasible $D$ is divisible by the generator indexed
by $\min\{v_2(D),\ceil{n/2}\}$. Every listed generator satisfies
\eqref{eq:gaussian}, as do its positive multiples. Taking the least
integer in this union proves the second formula in \eqref{eq:generators}.
\end{proof}

\subsection{Rounding and the number of candidates}

\begin{proposition}[At most four candidates]\label{prop:four-candidates}
Suppose $m>1$, and set $H=\floor{n/2}$ and $J=\ceil{n/2}$.
For $m>8$ the minimum in \eqref{eq:generators} may be taken over
\[
 \{\max(0,H-2),\ldots,H\}\ \cup\ \{J\}.
\]
In this range of $m$ one has
\begin{equation}\label{eq:gauss-recurrence}
 M_{n+6}=8mM_n\qquad(n\ge4).
\end{equation}
The only other possible norm is $m=5$, for which
\begin{equation}\label{eq:m5}
 M_1=M_2=5,\qquad
 M_{3u+s}=2^s5^u\qquad(u\ge1,\ s\in\{0,1,2\}).
\end{equation}
\end{proposition}

\begin{proof}
For $0\le k\le H$ the second term in the maximum defining $A_r(n,k)$
dominates. Since $e_r$ is an integer, increasing $k$ by three in this
range decreases $A_r(n,k)$ by exactly $e_r$. Thus
\begin{equation}\label{eq:step3}
 G_{n,k+3}=\frac8mG_{n,k}\qquad(0\le k,\ k+3\le H).
\end{equation}
When $m>8$ it suffices to keep the last available index in each residue
class modulo three and the possible extra endpoint $J$. If $n\ge4$,
then $H\ge2$ and the resulting set of indices shifts by three when
$n$ increases by six. The identity
\[
 A_r(n+6,k+3)=e_r+A_r(n,k)
\]
holds for both terms of the maximum. Each candidate is therefore
multiplied by $8m$, proving \eqref{eq:gauss-recurrence}.

An odd sum of two squares is $1$ modulo $4$, so $1<m\le8$ forces $m=5$.
In this case, dropping the first term of the maximum gives the lower
bound $G_{n,k}\ge 2^k5^{\ceil{(n-k)/3}}$. This last expression increases
by the factor $8/5$ every three steps. For $n=3u+s$ with $u\ge1$
it is least among $k=0,1,2$ at $k=s$. Indeed, $k<s$ costs at least
$5^{u+1}>2^s5^u$, whereas $k>s$ costs $2^k5^u$. Since $s\le H$ and
$\ceil{n/6}\le u$, the bound is attained at $k=s$. The cases $n=1,2$
follow directly from \eqref{eq:generators}.
\end{proof}

\begin{remark}\label{rem:gauss-initial}
For $m>8$ the recurrence also holds at $n=3$. At $n=9$ the only
candidate in the displayed set that is not a translate of one at
$n=3$ is $k=2$. It loses to $k=3$, since
\[
 G_{9,2}=4m^2\prod_{r\mid m}r^{\ceil{e_r/3}}>8m^2=G_{9,3}.
\]
No uniform extension to $n=1$ or $2$ is possible. For $\alpha=3+2i$
one has $m=13$, and \eqref{eq:generators} gives $M_1=M_2=13$,
$M_7=338$ and $M_8=676$, whereas $8\cdot13^2=1352$.
\end{remark}

\subsection{Ordinary cost and prescribed norm valuations}

Minimizing the size of $D$ and prescribing all its norm-prime
valuations at their lower bounds are different optimizations.
To state the latter, set
\[
 U_n=\prod_{r\mid m} r^{\ceil{ne_r/6}} .
\]
When prescribing these valuations we first allow only the prime $2$
in addition to those of $U_n$. By \eqref{eq:gaussian}, allowing further
primes would leave the minimum required exponent at $2$ unchanged.

\begin{proposition}\label{prop:gauss-rate}
For the Gaussian order and $m>1$,
\begin{equation}\label{eq:gauss-rate}
 L=\lim_{n\to\infty}\frac{\log M_n}{n}
   =\min\left\{\frac{\log m}{3},
                \frac{\log m}{6}+\frac{\log2}{2}\right\}.
\end{equation}
For all $n\ge1$ and all integers $k\ge0$,
\begin{equation}\label{eq:norm-face}
 2^kU_n\in S_n
 \quad\Longleftrightarrow\quad
 k\ge \kappa_n:=
 \max\left\{0,\max_{r\mid m}
       \left(n-\floor{\frac{3\ceil{ne_r/6}}{e_r}}\right)\right\}.
\end{equation}
In particular $m^j2^k\in S_{6j}$ if and only if $k\ge3j$ for $j\ge1$.
\end{proposition}

\begin{proof}
Writing $x=v_2(D)/n$ in \eqref{eq:gaussian}, we obtain
\[
 \frac{\log D}{n}
 \ \ge\ x\log 2+
     \max\left\{\frac16,\frac{1-x}{3}\right\}\log m .
\]
The right side is affine for $0\le x\le1/2$ and increases for $x\ge1/2$.
Its minimum occurs at $0$ or $1/2$. The logarithms of
$G_{n,0}$ and $G_{n,\ceil{n/2}}$ differ from $n$ times the corresponding
two values by a bounded amount. Indeed each prime contributes at most
one unit of rounding to its exponent. This proves \eqref{eq:gauss-rate}.

For the second assertion, substitute $a_r=\ceil{ne_r/6}$ in
\eqref{eq:gaussian} and solve for the integer $k$. At $n=6j$ the
substitution gives $a_r=je_r$ and $\kappa_{6j}=3j$. Tensoring
\eqref{eq:gaussraw} three times gives $8m\in S_6$, so the equality
case at $6j$ is also realized by a tensor product of $j$ such maps.
\end{proof}

\section{Stable cost and separation of orders}\label{sec:cost}

We return to the general imaginary quadratic order, with $m>1$.
Retain $U_n$ as above and set
\[
 V_n=\prod_{r\mid m}r^{\ceil{ne_r/3}},\qquad
 C=\frac{B^2}{\gcd(2,h)},\qquad d_\ell=v_\ell(C).
\]
Every multiple of a feasible $D$ is feasible by scaling one station
by the cube of the extra factor. Tensoring two witnesses and regrouping
station factors gives $S_n S_s\subseteq S_{n+s}$. The $n$-fold tensor
power of \eqref{eq:pure-map} has scalar $m^n$, which divides $V_n^3$.
Thus $V_n\in S_n$ and $M_n$ is finite.
Consequently $\log M_n$ is a nonnegative subadditive sequence and
\begin{equation}\label{eq:ordinary-limit}
 L=\lim_{n\to\infty}\frac{\log M_n}{n}
   =\inf_{n\ge1}\frac{\log M_n}{n}.
\end{equation}
Indeed, for fixed $s$ write $n=us+v$ with $0\le v<s$ and use
$\log M_n\le u\log M_s+\max_{0\le v<s}\log M_v$, taking $M_0=1$.
Division by $n$ and then the infimum over $s$ give the claim.

\subsection{Separate minima and the cost of a single denominator}

\begin{proposition}[One-coordinate projections]\label{prop:coordinate-projections}
For every prime $p$ and every $n\ge1$,
\begin{equation}\label{eq:coordinate-projections}
 g_{p,n}:=\min_{D\in S_n}v_p(D)=\ceil{\frac{nv_p(m)}{6}},
 \qquad \gcd S_n=U_n .
\end{equation}
In fact $\{v_p(D):D\in S_n\}=g_{p,n}+\Z_{\ge0}$.
\end{proposition}

\begin{proof}
At a norm prime, the lower bound is Theorem~\ref{thm:universal-obstruction}.
Put $J_n=\prod_{\ell\mid B}\ell^{\ceil{nd_\ell/6}}$.
The scalar $(Cm)^n$ obtained by tensoring \eqref{eq:rawpair} $n$ times
divides $(U_nJ_n)^6$. Padding the output by the integer quotient and
applying Lemma~\ref{lem:extract} with exponent two proves $U_nJ_n\in S_n$.
As $\gcd(m,B)=1$, this denominator attains the lower bounds at all norm
primes. At every prime outside the norm the denominator $V_n$ attains
zero. These two witnesses determine the gcd. Multiplying an attaining
denominator by successive powers of $p$ gives the whole projection.
\end{proof}

\begin{theorem}[Stable bounds and an exact region]\label{thm:stable}
The ordinary cost satisfies
\begin{align}
 L&\ge\min\left\{\frac{\log m}{3},
              \frac{\log m}{6}+\frac{\log B}{4}\right\},
              \label{eq:stablelower}\\
 L&\le\min\left\{\frac{\log m}{3},
              \frac{\log m+\log C}{6},
              \frac{\log m}{6}+\frac{2\log B}{7}\right\}.
              \label{eq:stableupper}
\end{align}
In particular $L=(\log m)/3$ whenever $B^3\ge m^2$. For every admissible
datum with $m>1$ there is a strictly positive difference
\begin{equation}\label{eq:stablegap}
 L-\lim_{n\to\infty}\frac{\log\gcd S_n}{n}
 \ \ge\ \min\left\{\frac{\log m}{6},\frac{\log B}{4}\right\}>0 .
\end{equation}
\end{theorem}

\begin{proof}
Fix one feasible $D$ and put
\[
 \lambda=\max\left\{0,\max_{r\mid m}\left(n-\frac{3a_r}{e_r}\right)\right\}.
\]
Theorem~\ref{thm:universal-obstruction} gives $0\le\lambda\le n/2$ and
$k_\ell\ge b_\ell\lambda/2$ at every discriminant prime. By definition,
$a_r\ge e_r(n-\lambda)/3$. The two sets of primes are disjoint, giving
\begin{equation}\label{eq:stable-finite}
 D\ge m^{(n-\lambda)/3}B^{\lambda/2}
   =m^{n/3}\left(\frac{B^3}{m^2}\right)^{\lambda/6}
   \ge \min\{m^{n/3},m^{n/6}B^{n/4}\}.
\end{equation}
The endpoints of the interval for $\lambda$ give the final inequality.
Taking logarithms proves \eqref{eq:stablelower}.

For \eqref{eq:stableupper}, the pure output map gives $m\in S_3$
and three tensor copies of \eqref{eq:rawpair} give $Cm\in S_6$.
Likewise, three copies of \eqref{eq:recursiveidentity} give
\[
 m^{N_j/2}B^{(6N_j+2)/7}\in S_{3N_j}.
\]
The infimum in \eqref{eq:ordinary-limit} is bounded above by the
corresponding three rates. As $j$ tends to infinity, the last tends to
$(\log m)/6+2(\log B)/7$. This use of a limit concerns only a real cost.
Every denominator used in the argument has a finite witness.
The first endpoint of \eqref{eq:stablelower} is the minimum when
$B^3\ge m^2$. Finally \eqref{eq:coordinate-projections} gives
$\lim_n n^{-1}\log\gcd S_n=(\log m)/6$, and $B\ge3$ since
$B\equiv0\text{ or }3\pmod4$. Subtraction proves \eqref{eq:stablegap}.
\end{proof}

For example, $\omega^2=\omega-m$ and $\alpha=\omega$ give $B=4m-1$
for each integer $m>1$. These data lie in the exact region.
The finite minima require additional care, since the prime powers in
$V_n$ are rounded individually.

\begin{proposition}[A criterion for the pure minimum]\label{prop:pure}
For a prime $\ell\mid B$ put
\[
 P_\ell=\prod_{r\mid m}r^{\ceil{2e_r/(3b_\ell)}} .
\]
If $\ell\ge P_\ell$ for one such $\ell$, then $M_n=V_n$ for every $n\ge1$.
\end{proposition}

\begin{proof}
Write $k=v_\ell(D)$ for a feasible $D$. The joint obstruction gives
\[
 \ceil{\frac{ne_r}{3}}-a_r
 \le \ceil{\frac{2e_r k}{3b_\ell}}
 \le k\ceil{\frac{2e_r}{3b_\ell}} .
\]
Multiplying the resulting bounds at the norm primes gives
$V_n\le P_\ell^k\prod_{r\mid m}r^{a_r}\le D$.
The pure output map attains $V_n$.
\end{proof}

\subsection{Two orders in the same field}

The distinction in \eqref{eq:stablegap} persists when even the element
of the field is fixed. The following comparison keeps every
one-coordinate projection in \eqref{eq:coordinate-projections}
unchanged at every power.

\begin{theorem}[Separation of orders]\label{thm:orders}
Let $q$ be an odd prime, put $t=q^2+4$, and use $\alpha=(2+qi)^6$
in both $R_1=\Z[i]$ and $R_q=\Z[qi]$. Both data are admissible.
For every prime $p$ and $n\ge1$,
\[
 g_{p,n}(R_1)=g_{p,n}(R_q)=n\,v_p(t).
\]
Nevertheless,
\begin{align}
 M_n(R_1)&=t^n2^{\ceil{n/2}},&
 M_n(R_q)&\ge t^n(2q)^{\ceil{n/2}},\label{eq:order-minima}\\
 \frac{M_n(R_q)}{M_n(R_1)}&\ge q^{\ceil{n/2}},&
 L(R_q)-L(R_1)&\ge\frac12\log q.\label{eq:order-gap}
\end{align}
\end{theorem}

\begin{proof}
The common norm is $m=t^6$. For $d=1,q$ the absolute discriminant
of $\Z[di]$ is $4d^2$, and the coefficient of $di$ in $\alpha$ is
\[
 b_0=4(q/d)(3q^4-40q^2+48)\equiv1024(q/d)\pmod t .
\]
Here the congruence follows from $q^2\equiv-4\pmod t$. As $t$ is odd
and coprime to $q$, we have $\gcd(t^6,4d^2|b_0|)=1$. This also covers
composite $t$. The projection formula follows from
Proposition~\ref{prop:coordinate-projections}.

Write $f_r=v_r(t)$, so $e_r=6f_r$. In $R_1$ the generators in
\eqref{eq:generators} become $2^k t^{\max\{n,2(n-k)\}}$.
In $R_q$ let $D$ be any feasible denominator and set
$k=\min\{v_2(D),v_q(D)\}$. Both discriminant valuations are two.
Applying Theorem~\ref{thm:universal-obstruction} at these two primes
and at every $r\mid t$ gives
\[
 a_r\ge f_r\max\{n,2(n-k)\},\qquad
 D\ge(2q)^k t^{\max\{n,2(n-k)\}}.
\]
The second bound uses the pairwise coprimality of $2,q,t$.

For either $z=2$ or $z=2q$, consider the expression
$z^k t^{\max\{n,2(n-k)\}}$ for integers $k\ge0$.
Successive ratios up to $\floor{n/2}$ are $z/t^2<1$, and from
$\ceil{n/2}$ onwards they are $z>1$. For odd $n$ the intervening
ratio is $z/t<1$ because $2q<q^2+4$. Thus in both cases the minimum
occurs at $\ceil{n/2}$. This proves \eqref{eq:order-minima}.
Division and passage to the limit give \eqref{eq:order-gap}.
\end{proof}

The stable differences are unbounded as $q$ ranges over odd primes.
Only the maximal order in this comparison has been assigned an exact
spectrum. The estimate for $R_q$ requires no assertion that its
displayed lower bound is attained.

\section{The boundary at discriminant \texorpdfstring{$-7$}{-7}}\label{sec:seven}

Let $\omega^2=\omega-2$ and $\alpha=\omega$, so $B=7$ and $m=2$.
Write $a=v_2(D)$ and $k=v_7(D)$. Theorem~\ref{thm:universal-obstruction}
and Theorem~\ref{thm:strictcone} give, respectively,
\begin{align}
 D\in S_n&\ \Longrightarrow\ n\le6a,\quad n\le3a+2k,
       \label{eq:sevennecessary}\\
 n\le6a,\quad \bigl(n\le3a\ \text{or}\ 7k>4(n-3a)\bigr)
       &\ \Longrightarrow\ D\in S_n.
       \label{eq:sevenrecursive}
\end{align}
Both assertions allow $D$ to have other prime factors.
In \eqref{eq:sevenrecursive} the strict inequality permits a finite
level of the recursive construction to be chosen. Its limit alone
supplies no witness on the equality boundary.

\subsection{Ordinary minima and the auxiliary exponent}

In Proposition~\ref{prop:pure} we have $P_7=2\le7$. Consequently
\begin{equation}\label{eq:seven-minima}
 M_n=2^{\ceil{n/3}},\qquad M_{18}=64,\qquad L=\frac{\log 2}{3}.
\end{equation}
For example, $56=2^3\cdot7$ is ruled out at $n=18$ by
$3v_2(56)+2v_7(56)=11<18$. The pure map realizes $64$ on all the
outer blocks of the eighteenth power.

Now prescribe the least possible exponent at $2$ for powers $6j$.
Put $h_0=0$ and
\[
 h_j=\min\{k\in\Z_{\ge0}:2^j7^k\in S_{6j}\}\qquad(j\ge1).
\]
Applying \eqref{eq:sevennecessary} and \eqref{eq:sevenrecursive} at
$n=6j$ and $a=j$ gives
\begin{equation}\label{eq:hbound}
 \ceil{3j/2}\le h_j\le\floor{12j/7}+1,\qquad
 h_1=2,\qquad h_2\in\{3,4\}.
\end{equation}
Indeed the sufficient inequality is $7k>12j$, including when $7\mid j$.
Tensoring witnesses gives $h_{j+s}\le h_j+h_s$. The division argument
of \eqref{eq:ordinary-limit} now yields
\begin{equation}\label{eq:etabound}
 \eta:=\lim_{j\to\infty}\frac{h_j}{j}
      =\inf_{j\ge1}\frac{h_j}{j},\qquad
 \frac32\le\eta\le\frac{12}{7}.
\end{equation}
The restriction to $2^j7^k$ is part of this definition.
The unrestricted minima in \eqref{eq:seven-minima} do not impose it.

\begin{proposition}[Rounding of the restricted budget]\label{prop:seven-rounding}
If the infimum in \eqref{eq:etabound} is attained, then
$h_j=\ceil{j\eta}$ for every $j\ge1$. Otherwise
$h_j=\floor{j\eta}+1$ for every $j\ge1$.
\end{proposition}
\begin{proof}
Let $j\ge1$ and $k\ge0$ be integers. If $k/j>\eta$, choose $s\ge1$
with $h_s/s<k/j$. If $k/j=\eta$ and the infimum is attained, choose
an attaining $s$ instead. In either case $jh_s\le sk$.
Tensoring $j$ copies of a witness for $h_s$ and padding the output gives
$(2^j7^k)^s\in S_{6js}$. Lemma~\ref{lem:extract} yields
$2^j7^k\in S_{6j}$. Conversely every feasible ratio $k/j$ is at least
$\eta$, and equality forces attainment. Taking least integers proves
the two formulas.
\end{proof}

\subsection{A single unresolved denominator}

The first opportunity to attain the ratio $h_j/j=3/2$ occurs at
$j=2$. We record this equality case as a conjecture.

\begin{conjecture}\label{conj:seven-atom}
For the order and element of this section,
\[
 1372=2^2 7^3\in S_{12}.
\]
\end{conjecture}

\begin{proposition}[Consequences of the critical denominator]\label{prop:critical}
Conjecture~\ref{conj:seven-atom} is equivalent to the following assertion
for all $n\ge1$ and $D\ge1$.
\begin{equation}\label{eq:conditional-seven-spectrum}
 D\in S_n \quad\Longleftrightarrow\quad
 n\le6v_2(D)\ \text{ and }\ n\le3v_2(D)+2v_7(D).
\end{equation}
It is also equivalent to $\eta=3/2$ with the infimum attained.
Under these equivalent conditions $h_j=\ceil{3j/2}$ for every $j\ge1$.
\end{proposition}

\begin{proof}
Necessity in \eqref{eq:conditional-seven-spectrum} is unconditional.
Assume the conjecture and suppose the displayed inequalities hold.
If $3a\ge n$, then $2^n\mid D^3$ and the pure map suffices.
Otherwise take $2(6a-n)$ copies of the conversion $2\in S_3$
and $n-3a$ copies of the conjectured conversion $1372\in S_{12}$.
These multiplicities are nonnegative. Their product has
\[
 \begin{aligned}
  3\cdot2(6a-n)+12(n-3a)&=6n
     &&\text{system copies},\\
  2(6a-n)+2(n-3a)&=6a
     &&\text{powers of }2\text{ in the denominator},\\
  3(n-3a)&\le6k
     &&\text{powers of }7\text{ in the denominator}.
 \end{aligned}
\]
It therefore gives a denominator dividing $D^6$ at $6n$ copies.
Padding and exact sixth-power extraction prove $D\in S_n$. Conversely,
\eqref{eq:conditional-seven-spectrum} at $n=12$, $D=1372$ gives the conjecture.

If the conjecture holds, \eqref{eq:hbound} implies $h_2=3$, which attains
the lower bound for $\eta$ in \eqref{eq:etabound}. If $\eta=3/2$ is
attained, Proposition~\ref{prop:seven-rounding} gives $h_j=\ceil{3j/2}$
for all $j$, hence $h_2=3$.
\end{proof}

Conjecture~\ref{conj:seven-atom} remains open. Even $h_2=4$ would
leave open the possibility of an unattained infimum equal to $3/2$.
The distinction between attainment and a limiting rate is thus
essential here.

\section{Structural reductions at the critical boundary}\label{sec:critical-structure}
Throughout this section $\omega^2=\omega-2$, $\alpha=\omega$, and
$\delta=2\omega-1$, so $\delta^2=-7$. We retain the original tensors
$X=A_R\oplus2A_R$ and $Y=C_\omega\oplus C_\omega$.
The results are necessary reductions of the open critical assertion, not
a decision of Conjecture~\ref{conj:seven-atom}.

\subsection{An equivalent four-copy problem}
\begin{proposition}[Exact four-copy reduction]\label{prop:raw-four}
The assertion $1372\in S_{12}$ is equivalent to the existence of a
nonzero finite integer tensor $K$ and integer station matrices satisfying
\begin{equation}\label{eq:raw-four}
\act(F_1,F_2,F_3)(X^{\otimes4}\boxtimes K)
 =1372(Y^{\otimes4}\boxtimes K).
\end{equation}
The scalar here is $1372$. Its cube occurs at twelve copies.
\end{proposition}
\begin{proof}
Put $U=X^{\otimes4}$ and $V=1372Y^{\otimes4}$. A twelve-copy witness
is exactly a catalytic conversion $U^{\otimes3}\boxtimes K_0
\longrightarrow V^{\otimes3}\boxtimes K_0$.
The mixed-power argument of Lemma~\ref{lem:extract} gives a four-copy
witness with the same returned tensor
\[
\bigl(U^{\otimes2}\oplus(U\boxtimes V)\oplus V^{\otimes2}\bigr)
\boxtimes K_0.
\]
All its coordinates are integers and it is nonzero. Conversely, tensor
three copies of \eqref{eq:raw-four}; the returned catalyst is
$K^{\otimes3}$. This operation uses the genuine powers on both sides.
\end{proof}

For every witness in the rest of this section, first apply
Lemma~\ref{lem:support} to the saturated station supports. Write $K$ for
the resulting concise catalyst and $d_i(K)$ for its station dimensions.
All primitive states refer to its centroid over $E=\Q(\omega)$, before
any further extension of scalars.

\subsection{An obstruction for one primitive centroid state}
\begin{theorem}\label{thm:one-primitive}
Equation~\eqref{eq:raw-four} has no solution for a nonzero finite integer
catalyst whose centroid on these supports over $E$ has only the
idempotents zero and one. Its station dimensions may differ and its
centroid may contain nilpotents.
\end{theorem}
\begin{proof}
Split the four system factors as in Section~\ref{sec:universal-obstruction}.
There is now one common matching of the labels $(u,\tau)$, with
$u,\tau\in\{0,1\}^4$, because the catalyst has only one primitive
centroid state. The sixteen source roots of the heavy outer word
$u=1111$ have distinct targets $(v,s)$. On each matched component,
\begin{equation}\label{eq:one-state-edge}
16\act(H_1,H_2,H_3)K=1372\beta_s K,
\qquad \beta_s=\omega^{4-|s|}\barw^{|s|}.
\end{equation}
At the two embeddings in $\Q_2$ all $H_i$ are integral, since the system
evaluation frames are unimodular there. The scalar on the right after
division by $16$ has valuations $2-|s|$ and $|s|-2$. Integral maps cannot
decrease the content of the same nonzero tensor $K$, so $|s|=2$.
Writing $T_v$ for the reached roots at target outer word $v$, we obtain
\begin{equation}\label{eq:sixteen-supports}
T_v\subseteq\{s:|s|=2\},\qquad\sum_v|T_v|=16.
\end{equation}

Write $\mathcal O=\Z_7[\delta]$ for the valuation ring of $\Q_7(\delta)$,
with uniformizer $\delta$ and residue field $\F_7$. Put
$s_A=\prod_{j\in A}s_j$. Apply the original heavy-source
column $e_\omega^{\otimes4}$ at each input and $e_1^{\otimes4}$ at the
output, with an arbitrary catalyst vector. At the inputs adjust the target
split value by $d_s=\pm\delta^4$. The dual-frame identity
\eqref{eq:dualN} makes the resulting matrix-valued functions actual
integral evaluation polynomials
\[
U_i(v,s)=\sum_{A\subseteq[4]}\delta^{|A|}C_{i,v,A}s_A,
\qquad C_{i,v,A}\in\End_{\mathcal O}(\mathcal O^{d_i(K)}).
\]
At a reached target they are $(d_s/d_\tau)H_i$ for $i=1,2$ and $H_3$
for $i=3$; elsewhere they vanish. No catalyst projector is inserted.
Their values vanish below weight two, so finite differences kill all
coefficients of degree less than two. It follows that $\delta^{-2}U_i$
is coefficientwise integral and reduces to a Boolean polynomial of degree
at most two.

On $T_v$, $\beta_s=4$ and the two input signs have product one.
Equation~\eqref{eq:one-state-edge} and $\delta^6=-343$ therefore give
\[
\act(\delta^{-2}U_1,\delta^{-2}U_2,\delta^{-2}U_3)K=-K.
\]
Scale $K$ to have a nonzero reduction $\bar K$ and negate one station.
We obtain degree-at-most-two functions $L_{i,v}$ over $\F_7$, zero off
$T_v$, for which
\begin{equation}\label{eq:one-state-residual}
\act(L_{1,v}(s),L_{2,v}(s),L_{3,v}(s))\bar K
 =\mathbf1_{T_v}(s)\bar K.
\end{equation}
In particular no station matrix at a supported point is zero.

Every scalar matrix entry $f$ is supported at weight two. Walsh inversion holds over $\F_7$ since $16$ is a unit. Multiplication
by the full parity character fixes $f$. Its Walsh coefficients satisfy
$\widehat f(A)=\widehat f(A^c)$; the degree bound forces pure Walsh
level two. The cube adjacency operator has eigenvalue $4-2|A|=0$ on
this level and therefore annihilates every entry. At a weight-one word,
the sum of the matrices on its supported neighbours is zero at each
station.

Regard $T_v$ as an edge set on four vertices. A vertex cannot have one
supported incident edge, since its matrix would be zero. It cannot have
two: the matrices at the two edges would be negatives at all three
stations, contradicting \eqref{eq:one-state-residual} and $2\bar K\ne0$.
Every nonisolated vertex thus has degree three. Any edge forces all four
vertices to be nonisolated and all six edges to be present. Consequently
each nonempty $T_v$ has size six, contradicting
\eqref{eq:sixteen-supports}.
\end{proof}

The mixed-power catalyst in Proposition~\ref{prop:raw-four} can have
several primitive centroid states. Theorem~\ref{thm:one-primitive}
therefore gives no nonexistence conclusion for unrestricted catalysts.

\subsection{Exact charges on a closed family of states}
We next assume an arbitrary witness \eqref{eq:raw-four}. A primitive
component of $K_E$ will be denoted $K_J$, with station spaces $V_i(J)$.
Each heavy source root gives an edge $J\to J'$ and a common target
$(v,s)$ satisfying
\begin{equation}\label{eq:critical-edge}
16\act(H_1,H_2,H_3)K_J=1372\beta_sK_{J'}.
\end{equation}
There are sixteen outgoing labelled edges from each state, and dimensions
at a given station are constant along every edge. Here $H_i$ denotes
the restriction of the actual split block to a map $V_i(J)\to V_i(J')$,
as in \eqref{eq:primitive-row}.

\begin{lemma}[Closed charge core]\label{lem:critical-core}
There is a nonempty family of states closed under all heavy edges and
integer charges $p(J)$ such that
\begin{equation}\label{eq:charge-edge}
|s|=2+p(J')-p(J)
\end{equation}
on every edge in that family. The three maps on an edge are lattice
isomorphisms at both norm embeddings into $\Q_2$.
\end{lemma}
\begin{proof}
For a concise tensor $T$ on chosen lattices over a discrete valuation
ring, let $\mu_i(T)$ be the valuation of the ideal of maximal minors of
its $i$th flattening. The entries may be fractional; scalar multiplication
reduces to the integral case. Cauchy--Binet gives
\[
\mu_i(\act(A_1,A_2,A_3)T)
\ge\mu_i(T)+v(\det A_i)
\]
when all $A_i$ are integral. Use the saturated support lattices
$V_i(J)_f\cap\Z_2^{d_i(K)}$ and $V_i(J)_g\cap\Z_2^{d_i(K)}$.
The unprojected split blocks are integral at both embeddings and map the
source intersections into the target intersections. In
\eqref{eq:critical-edge} the two scalar valuations are $2-|s|$ and
$|s|-2$ after division by $16$. A scalar of valuation $c$ adds
$c\dim V_i(J)$ to the valuation of the maximal minors at station $i$.
The two scalar contributions therefore cancel. Thus
\[
\Psi(J)=\sum_i\frac{\mu_{i,f}(K_J)+\mu_{i,g}(K_J)}{\dim V_i(J)}
\]
does not decrease along any edge. The states maximizing this finite set
of values form a nonempty closed family. On it every determinant
valuation is zero, so all edge maps are lattice isomorphisms at both
places. Let $p(J)$ be the content of $K_J$ in the saturated $f$-lattices.
Content is preserved under these isomorphisms, and
\eqref{eq:critical-edge} gives
$p(J)=2-|s|+p(J')$, as required.
\end{proof}

Choose a sink strongly connected component in this closed family and
retain it. From now on extend these spaces to $\Q_7(\delta)$ and let $J$
range over the retained states. Write $V_i=\bigoplus_JV_i(J)$, and let
$P_i$ act by the integer
$p(J)$ on $V_i(J)$. These are a centroid triple of $\sum_JK_J$.
Restrict the adjusted columns of \eqref{eq:adjusted-column} at four copies
to these spaces. Closedness keeps their images in $V_i$. Each contributing
primitive block shifts the charge by $|s|-2$ by \eqref{eq:charge-edge},
so these columns give functions
\begin{equation}\label{eq:core-columns}
U_{i,v}(s)=\sum_{A\subseteq[4]}\delta^{|A|}C_{i,v,A}s_A,
\qquad [P_i,U_{i,v}(s)]=(|s|-2)U_{i,v}(s).
\end{equation}
Every $C_{i,v,A}$ preserves
$\Lambda_i=V_i\cap\mathcal O^{d_i(K)}$. Indeed it is an original integral
column coefficient; it preserves $V_i$ by finite differences of the
values. If $F_aV_i=\bigoplus_{p(J)\le a}V_i(J)$, then
\begin{equation}\label{eq:coefficient-filtration}
C_{i,v,A}F_aV_i\subseteq F_{a+|A|-2}V_i.
\end{equation}
This follows by expressing the coefficient as a linear combination of
values at $s=\mathbf1_T$, $T\subseteq A$, whose shifts are at most
$|A|-2$. Division by a nonzero scalar does not change the subspace
inclusion. No primitive projector has been applied to these coefficients.

\subsection{One lattice for the charge and all original coefficients}
\begin{proposition}\label{prop:charge-lattice}
At each station there is a full $\mathcal O$-lattice $L_i$ preserved by
$P_i$ and by every
$T_{i,v,A}=\delta^{|A|-2}C_{i,v,A}$. Its reduction has a finite integer
grading in which $\overline T_{i,v,A}$ has degree $|A|-2$. If $S_i$
acts by the grade, then $\overline P_i=S_i+N_i$, where $N_i$ lowers grade
by one. Moreover,
\begin{equation}\label{eq:deletion-relations}
[N_i,\overline T_{i,v,A}]
 =\sum_{j\in A}\overline T_{i,v,A\setminus\{j\}},
\qquad [N_i^7,\overline T_{i,v,A}]=0.
\end{equation}
\end{proposition}
\begin{proof}
Suppress station indices and set $Q_0=\delta P$. Comparing Boolean
coefficients in \eqref{eq:core-columns}, using $s_j^2=s_j$, gives
\begin{equation}\label{eq:charge-coefficient}
[Q_0,C_{v,A}]=\delta(|A|-2)C_{v,A}
                    +\sum_{j\in A}C_{v,A\setminus\{j\}}.
\end{equation}
If $p_1,\ldots,p_r$ are the distinct charges, then
$\prod_{j=1}^r(Q_0-\delta p_j)=0$. Define
$\Gamma=\sum_{a=0}^{r-1}Q_0^a\Lambda$.
This is a full lattice stable under $Q_0$. For any coefficient $C$,
\[
CQ_0^a=\sum_{b=0}^a(-1)^b\binom ab
             Q_0^{a-b}(\operatorname{ad}Q_0)^b(C).
\]
Equation~\eqref{eq:charge-coefficient} makes every iterated commutator
an integral combination of coefficient matrices. Hence $C\Gamma\subseteq
\Gamma$ as well.

The sublattices $\Gamma\cap F_aV$ are nested and saturated. Choose a basis
$e_{a,j}$ adapted to them and put
$L=\bigoplus_{a,j}\mathcal O\delta^ae_{a,j}$.
Negative charges are allowed. By \eqref{eq:coefficient-filtration}, an
entry of $C_{v,A}$ from grade $a$ to grade $b$ is integral and vanishes
unless $b\le a+|A|-2$. The corresponding entry of $T_{v,A}$ on $L$ has
the additional factor $\delta^{|A|-2+a-b}$. It is integral and can
survive reduction only when $b=a+|A|-2$.

On the associated charge filtration $Q_0$ acts by $\delta a$. Thus
$Q_0e_{a,j}=\delta a e_{a,j}+\sum_{b<a,k}c_{b,k}e_{b,k}$ with integral
$c_{b,k}$. After division by $\delta$ and change to the basis of $L$, the
off-diagonal factors are $\delta^{a-b-1}$. They are integral and survive
only when $b=a-1$. This proves the assertions about $P,S,N$.
Normalizing \eqref{eq:charge-coefficient} and subtracting the grading
commutator gives the first identity in \eqref{eq:deletion-relations}.
Seven successive deletions give zero, since $|A|\le4$. The identity
$(\operatorname{ad}N)^7=\operatorname{ad}(N^7)$ gives the second.
\end{proof}

Put $B_{i,v}(s)=\delta^{-2}U_{i,v}(s)$, which is integral on $L_i$ by
Proposition~\ref{prop:charge-lattice}. The next construction uses the
common matching and not just these separate integrality statements.

\subsection{An integral quotient retaining the complete transfer}
\begin{theorem}[The common-matching quotient]\label{thm:matching-quotient}
Every assumed witness \eqref{eq:raw-four} yields a nonzero finite-dimensional
space over $\Q_7(\delta)$,
\[
\mathcal Q=
\frac{V_1\otimes V_2\otimes V_3}{C_{\mathrm{cross}}},\qquad
C_{\mathrm{cross}}=
\bigoplus_{(J_1,J_2,J_3)\text{ not all equal}}
V_1(J_1)\otimes V_2(J_2)\otimes V_3(J_3),
\]
with a full integral lattice on which the complete correlated heavy
transfer $\mathcal M$ acts integrally and has eigenvalue $16$.
Here all tensor products in the displayed quotient are over
$\Q_7(\delta)$. The three charge actions descend to the same $P_{\mathcal Q}$.
On the residue, $Z=\overline P_{\mathcal Q}^7-\overline P_{\mathcal Q}$
is nilpotent and commutes with the transfer. Both the restriction of the
transfer to $\ker Z$ and the induced map on the quotient by
$\operatorname{im} Z$ retain the unit eigenvalue $16$.
\end{theorem}
\begin{proof}
For fixed $(v,s)$ put
$A_{v,s}=B_{1,v}(s)\otimes B_{2,v}(s)\otimes B_{3,v}(s)$.
For every target primitive state $J'$, there is at most one heavy source
pair $(\tau,J)$ in the actual matching. The same pair occurs at all
three stations. A source triple with labels not all equal therefore
cannot have a diagonal target triple. This proves
$A_{v,s}C_{\mathrm{cross}}\subseteq C_{\mathrm{cross}}$.

The quotient identifies with
$\bigoplus_JV_1(J)\otimes V_2(J)\otimes V_3(J)$.
On it, every surviving term uses the unique common source root, so the
induced $A_{v,s}$ is exactly the correlated transfer for that target.
Writing $\pi$ for projection, the image
$L_{\mathcal Q}=\pi(L_1\otimes_{\mathcal O}L_2\otimes_{\mathcal O}L_3)$
is full and torsion-free, with saturated kernel, and every $A_{v,s}$
preserves it. This defines the normalized transfer integrally on the
quotient without a division by $\delta^8$.

Let $z=\barw/\omega$, a seven-adic unit, and
$\widetilde K_J=z^{p(J)}K_J$. By \eqref{eq:critical-edge},
\eqref{eq:charge-edge}, $\beta_s=4z^{|s|-2}$ and $\delta^6=-343$,
the two input signs cancel and each normalized matched
edge sends $\widetilde K_J$ to $-\widetilde K_{J'}$.
Let $A_{J',J}$ count edges from $J$ to $J'$ in the retained graph.
The adjacency matrix $A$ has column sums sixteen. It has a positive rational vector $w$ with
$Aw=16w$: a stationary probability vector exists by averaging powers
of $A/16$, is strictly positive by strong connectivity, and can be
chosen rational because the defining affine equations are rational.
Scale $w$ to positive integers and put
\[
K_* =\sum_Jw_J\widetilde K_J,\qquad
\mathcal M=-\sum_{v,s} A_{v,s}|_{\mathcal Q}.
\]
The diagonal components are independent, so $K_*\ne0$, and
$\mathcal M K_*=16K_*$. A scalar makes it primitive on $L_{\mathcal Q}$,
giving a nonzero eigenvector after reduction.

Write $\overline{\mathcal Q}=L_{\mathcal Q}/\delta L_{\mathcal Q}$.
Each $P_i$ preserves the tensor-product lattice and $C_{\mathrm{cross}}$.
Their actions agree on the quotient, and
$[P_{\mathcal Q},A_{v,s}]=(|s|-2)A_{v,s}$.
For $f(x)=x^7-x$, one has $f(x+d)=f(x)$ over $\F_7$ for every integer
$d$. Hence $Z=f(\overline P_{\mathcal Q})$ commutes with each residual
transfer. It is nilpotent: the eigenvalues of $P_{\mathcal Q}$ are
integers, and its characteristic polynomial modulo $7$ splits into
linear factors annihilated by a power of $f$.
For maximal $r$ with $Z^r\bar K_*\ne0$, this vector is an eigenvector
in $\ker Z$.
For coinvariants, restrict to the nonzero generalized $16$-eigenspace.
It is $Z$-stable; nilpotence gives a nonzero quotient by its $Z$-image.
The primary decomposition for $\mathcal M$ shows this quotient is the
$16$-primary component of $\overline{\mathcal Q}/Z\overline{\mathcal Q}$.
The original vector itself need not survive in the coinvariants.
\end{proof}

\begin{theorem}[A graded image lattice with the same unit spectrum]
\label{thm:graded-image}
There is a full lattice $I$ in the rational space $\mathcal Q$ of
Theorem~\ref{thm:matching-quotient}, graded by the exact integer charges,
which is stable under all $A_{v,s}|_{\mathcal Q}$. The same complete
transfer retains eigenvalue $16$ on its residue. The residue of $I$ is
a quotient of the graded station tensor product on which
\begin{equation}\label{eq:same-subset-transfer}
\overline T_{1,v,S}\otimes\overline T_{2,v,S}\otimes
\overline T_{3,v,S},\qquad S=\operatorname{supp}(s),
\end{equation}
acts as the induced $A_{v,s}$ and shifts each common grade by $|S|-2$.
\end{theorem}
\begin{proof}
Use the adapted bases of $L_i$ from Proposition~\ref{prop:charge-lattice}.
On a tensor basis vector of grades $(a_1,a_2,a_3)$, let $D(t)$ act by
$t^{-(a_1+a_2+a_3)}$. Choose a direct-sum lattice in $\mathcal Q$,
adapted to its primitive states, large enough to contain the projection
of the station tensor-product lattice. For $d=|s|-2$ define
\begin{equation}\label{eq:image-degeneration}
A_{v,s}(t)=t^{3d}D(t)A_{v,s}D(t)^{-1},\qquad
q(t)=t^{-3P_{\mathcal Q}}\pi D(t)^{-1}.
\end{equation}
Each station map has filtered degree at most $d$, so the first matrix
has entries in $\mathcal O[t]$. A component of the second matrix in a
primitive target of charge $p$ has exponent
$a_1+a_2+a_3-3p\ge0$, since $p\le\min(a_1,a_2,a_3)$.
It too is integral polynomial. The exact charge shift gives
\begin{equation}\label{eq:image-intertwining}
q(t)A_{v,s}(t)=A_{v,s}|_{\mathcal Q}\,q(t).
\end{equation}

At $t=0$ only triples with $a_1=a_2=a_3=p$ can survive. Their leading
charge-$p$ projections span the three station charge spaces over the
fraction field, and their diagonal primitive projections span every
summand of $\mathcal Q$. Thus $I=\operatorname{im}q(0)$ is a full
lattice, and \eqref{eq:image-intertwining} makes it stable under the
original quotient operators. It is the direct sum of its exact charge
pieces. The rational transfer and its characteristic polynomial are unchanged.
Its eigenvector $K_*$ can
again be scaled to be primitive on $I$, retaining eigenvalue sixteen.

Finally $B_{i,v}(s)=\sum_{A\subseteq S}T_{i,v,A}$. Its leading filtered
degree $d$ can come only from $A=S$. Proposition~\ref{prop:charge-lattice}
makes the residue of that coefficient homogeneous of degree $d$.
Therefore the residue of $A_{v,s}(0)$ is exactly
\eqref{eq:same-subset-transfer}. The surjection onto the image lattice,
reduced modulo $\delta$, proves the asserted quotient statement.
\end{proof}

\begin{remark}[The remaining compatibility problem]\label{rem:strict-gap}
The preceding theorems do not make $N_i$ or a tensor product with three
different target subsets act on the same quotient. In particular,
applying the deletion relations produces terms
\[
\overline T_{1,v,S\setminus\{j_1\}}\otimes
\overline T_{2,v,S\setminus\{j_2\}}\otimes
\overline T_{3,v,S\setminus\{j_3\}}.
\]
Their three degrees agree even when the deleted indices differ, so the
integer grading does not eliminate them. At three different target root
labels the predecessors can have the same catalyst state but different
source roots. The common-matching argument for a fixed target does not
remove these terms. Nor has the central-coinvariant quotient been
identified with the graded image quotient in a way that preserves the
required lowering operators. Strict decrease of the complete transfer on
a finite filtration remains unproved. A unit eigenvalue by itself gives
no contradiction.
\end{remark}

\appendix
\section{Mixed Walsh congruences and proper-support phases}\label{app:walsh}
This appendix records an original-coordinate integrality criterion for a
specified alternating-catalyst construction. The criterion concerns a
complete common permutation; it is not a classification of arbitrary
catalysts. The final example explains why an integral phase on a proper support
by itself supplies no complete conversion.

Retain the discriminant-$-7$ model. Set $n=12$, $q(s)=(-1)^{|s|}$,
$\beta_s=\omega^{12-|s|}\barw^{|s|}$, and let $\epsilon_3$ be the
alternating integer tensor with $\epsilon_3(0,1,2)=1$.
Let
\[
\pi:(u,\tau)\longmapsto(v,s)
\]
be a permutation of all $4^{12}$ system components satisfying
$\pi(u,\bar\tau)=(v,\bar s)$ whenever $\pi(u,\tau)=(v,s)$.
Choose $H_{v,s}\in\SL_3(\Z)$ with $H_{v,\bar s}=H_{v,s}$, and let
$\Pi_H$ place this matrix on each matched block.

\begin{proposition}[All-column criterion for this phase family]
\label{prop:mixed-walsh}
Use the split station blocks
\begin{equation}\label{eq:phase-blocks}
q(s)q(\tau)\delta^6H_{v,s},\quad
q(s)q(\tau)\delta^6H_{v,s},\quad
-\delta^6 2^{6-|u|}\beta_s H_{v,s}
\end{equation}
on each matched pair. These give integer matrices in all three original
station bases if and only if the following conditions hold for every
$u,v$ and $A,B\subseteq[12]$.
\begin{align}
|u|&\le6+\min(|s|,12-|s|)\quad\hbox{on every match},\label{eq:phase-capacity}\\
7^{\max(0,(|A|-|B|-6)/2)}&\mid C^{u,v}_{A,B}
\quad\hbox{entrywise when }|A|+|B|\hbox{ is even},\label{eq:phase-walsh}
\intertext{where}
C^{u,v}_{A,B}
&=\sum_{(\tau,s):\,\pi(u,\tau)=(v,s)}
(-1)^{\sum_{j\in A}s_j+\sum_{j\in B}\tau_j}H_{v,s}.\nonumber
\end{align}
When these conditions hold the matrices satisfy
\[
\act(F_1,F_2,F_3)(X^{\otimes12}\boxtimes\epsilon_3)
=1372^3(Y^{\otimes12}\boxtimes\epsilon_3).
\]
The phases may equivalently be specified in $\SL_3(\Z/343\Z)$ with
the same complement symmetry and divisibilities, then lifted to integers.
\end{proposition}
\begin{proof}
Let $\Phi=\left(\begin{smallmatrix}1&\omega\\1&\barw\end{smallmatrix}\right)$,
$J=\left(\begin{smallmatrix}-1&1\\1&0\end{smallmatrix}\right)$,
and use their twelfth tensor powers, extended by the outer and catalyst
identities. Put $G=\Phi_{12}^{-1}(\delta^6\Pi_H)\Phi_{12}$.
For $Q=\operatorname{diag}(q)$ the input frame is
$\Phi_{12}^{-\mathsf T}=\delta^{-12}Q\Phi_{12}J_{12}$ by \eqref{eq:dualN}.
The two copies of $Q$ cancel the signs in the input blocks, giving
\[
F_1=F_2=J_{12}^{-1}GJ_{12},\qquad F_3=-M_\beta G D_2,
\]
where $D_2$ is $2^{6-|u|}$ on the source outer block and $M_\beta$ is
output multiplication by $\omega_1\cdots\omega_{12}$. Thus the input
condition has the same degree direction as the output condition at seven.

At seven, replace the original generators by $\delta_j=2\omega_j-1$;
this is a unimodular change of basis there. The centered monomial on
$B$ evaluates at $\tau$ to $\delta^{|B|}(-1)^{\sum_{j\in B}\tau_j}$.
Walsh inversion on the target therefore gives the $(A,B)$ entry of $G$ as
\[
2^{-12}\delta^{6+|B|-|A|}C^{u,v}_{A,B}.
\]
Complement equivariance makes it zero at odd parity. At even parity,
the exponent is even and $\delta^2=-7$ gives exactly
\eqref{eq:phase-walsh}. Both $M_\beta$ and $D_2$ and their inverses are
integral at seven. At two the original evaluation frame is unimodular;
the two valuations of the output scalar in \eqref{eq:phase-blocks} are
$18-|u|-|s|$ and $6-|u|+|s|$. Since an integral determinant-one matrix
has a unit entry, their nonnegativity is equivalent to
\eqref{eq:phase-capacity}. At all other primes the evaluation frames
and scalar denominators are units. Complement equivariance gives
rationality, so these local conditions prove original integrality.

The two input signs have product one, and
$\act(H,H,H)\epsilon_3=(\det H)\epsilon_3$. On every matched
component the scalar becomes
$2^{|u|}\delta^{18}(-2^{6-|u|}\beta_s)=2^6 7^9\beta_s$.
The complete permutation therefore proves the stated tensor identity.
Finally the largest required power in \eqref{eq:phase-walsh} is $7^3$.
Gaussian elimination over the local ring $\Z/343\Z$ expresses every
determinant-one matrix as a product of elementary matrices: choose a unit
pivot, eliminate its row and column, and express the remaining diagonal
unit pairs as elementary products. Lifting the elementary entries gives
an exact determinant-one integer matrix. Choose the same lift at
complementary roots; all stated congruences are preserved.
\end{proof}

\subsection{A partial identity with an essential projection}
Let $\mathcal A=R^{\otimes12}$. If $T$ is a complement-invariant root
set, assume $H(\bar s)=H(s)$, with $H(s)$ zero off $T$ and in $\SL_3(\Z)$
on $T$. Write $W_A(H)=\sum_s(-1)^{\sum_{j\in A}s_j}H(s)$.
The values $\delta^6H(s)$ arise from $Z\in\operatorname{Mat}_3(\mathcal A)$
precisely when $W_A(H)$ at degrees eight, ten, and twelve is divisible
entrywise by $7,49,343$, respectively. Complement symmetry ensures
rationality and kills every odd Walsh sum. The centered
coefficient is $2^{-12}\delta^{6-|A|}W_A(H)$; the same argument at two
and the other primes as in Proposition~\ref{prop:mixed-walsh} completes
the original-lattice criterion.

For such a $Z$ let $M_Z$ act by multiplication on
$\mathcal A\otimes\Z^3$, and set $F=M_{Z^{\mathsf T}}^{\mathsf T}$.
The alternating determinant identity over the commutative ring
$\mathcal A$ gives
\begin{equation}\label{eq:partial-determinant}
\act(F,F,-M_Z)(A_{\mathcal A}\boxtimes\epsilon_3)
=7^9e_T(A_{\mathcal A}\boxtimes\epsilon_3),
\end{equation}
where $e_T$ is the rational indicator idempotent acting on the output. In fact
$\det Z=\delta^{18}e_T=-7^9e_T$, so the multiplier on the right is
integral. The input arguments are precomposed by $M_{Z^{\mathsf T}}$.
Before the output minus sign, the coefficient at three catalyst indices
is $\sum_{a,b,c}\epsilon_{abc}z_{\alpha a}z_{\beta b}z_{\gamma c}
=\epsilon_{\alpha\beta\gamma}\det Z$, proving the identity in the
original algebra basis.

Here is a short exact example on the complement of the middle layer,
which has $4096-924=3172$ points. For $w=0,\ldots,6$ define
\[
(r_w)=(1,18,-19,-19,18,1,0),\qquad
(c_w)=(1,1,2,4,4,0,0),
\]
and extend both sequences by symmetry $w\mapsto12-w$. Set
$a_w=\binom w8+\binom{12-w}8$ and $d_w=r_w+49c_w$.
Over $\Z/343\Z$ put
\[
H_w=\begin{pmatrix}d_w&7a_w&0\\42a_w&d_w&0\\0&0&d_w\end{pmatrix}.
\]
This is zero for $w=6$. For every other weight, $r_w^3=1\pmod{343}$
and $c_w=2a_w^2/r_w\pmod7$, so
\[
\det H_w=d_w^3-294a_w^2d_w=1\pmod{343}.
\]
For a symmetric weight function $b_w$, the Walsh sum on a subset of
size $j$ is the integer
\[
W_j(b)=\sum_{w=0}^{12}b_w
\sum_{a=\max(0,w-12+j)}^{\min(j,w)}
(-1)^a\binom ja\binom{12-j}{w-a}.
\]
Substitution yields
\[
\begin{array}{c|rrr}
j&8&10&12\\\hline
W_j(d)&-3164&-4508&141316\\
W_j(a)&32&0&0
\end{array}
\]
with $-3164=-452\cdot7$, $-4508=-92\cdot49$, and
$141316=412\cdot343$. The entries $7a$ and $42a$ satisfy the same
divisibilities. Lift the six distinct nonzero residue matrices to
$\SL_3(\Z)$, equally at complementary weights, and retain zero at
weight six. The criterion proves \eqref{eq:partial-determinant} on this
proper root set.

The projection in \eqref{eq:partial-determinant} is essential. A source
outer word of weight twelve can only reach target root weight six by
\eqref{eq:phase-capacity}, whereas the displayed phase vanishes there.
Thus this partial phase supplies neither a full source assignment nor a
solution of the complete common-matching conditions. The critical conjecture remains open.

\section*{Acknowledgements}
The authors used ChatGPT to assist with this research.

\end{document}